\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,hmargin=1.045in,top=1.02in,bottom=1.01in,headheight=14pt,headsep=16pt,footskip=26pt]{geometry}
\usepackage{enumitem,booktabs}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\setlist{leftmargin=1.85em,topsep=.25em,itemsep=.2em,parsep=0pt}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem*{conj}{Strong Alon--Tarsi basis conjecture \normalfont(DeVos)}
\newtheorem*{thma}{Theorem A}
\newtheorem*{thmb}{Theorem B}
\newtheorem*{thmc}{Theorem C}
\newtheorem*{thmd}{Theorem D}
\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}

\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\cC}{\mathcal C}
\newcommand{\CC}{\mathcal C}
\newcommand{\HH}{\mathbb H}
\newcommand{\cH}{\mathcal H}
\newcommand{\cL}{\mathcal L}
\newcommand{\cM}{\mathcal M}
\newcommand{\cR}{\mathcal R}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cS}{\mathcal S}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\mathrm d}
\newcommand{\ol}{\overline}
\newcommand{\wt}{\widetilde}
\newcommand{\del}{\smallsetminus}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\floor}[1]{\left\lfloor#1\right\rfloor}
\newcommand{\ceil}[1]{\left\lceil#1\right\rceil}
\newcommand{\one}{\mathbf 1}
\newcommand{\casehead}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\newcommand{\W}{W_2(k)}

\title[The strong Alon--Tarsi basis conjecture]{The strong Alon--Tarsi basis conjecture\\ in prime characteristic}
\author{Amir Jafari}
\address{New Uzbekistan University, Tashkent, Uzbekistan}
\date{}
\begin{document}
\begin{abstract}
DeVos asked whether the union of $p$ bases over a field of characteristic $p$ can be
partitioned into a basis and a list whose product is nonzero modulo $p$th powers.
We prove this through dimension five in characteristic three and through dimension
three for all primes. The first proof uses exchanges which force the trace of a
projection to vanish. The second lifts prescribed incidences in a weighted line
arrangement modulo $p^2$. In arbitrary dimension we characterize successful deletions
by orders of vanishing on connected flats, rounded down to $1$ modulo $p$.
For fixed dimension and large $p$, a basis can always be deleted from a spanning
list with at most $(1-\varepsilon)p\dim F$ labels in each subspace $F$.
At full size a counterexample must have two nested flats with counts close to
the same multiple of $p$, on opposite sides.
\end{abstract}
\maketitle

\section{The partition problem}\label{intro}

A determinant detects whether $n$ vectors in dimension $n$ form a basis. In
characteristic $p$, a permanent of a matrix built from $n(p-1)$ vectors detects a
coefficient that guarantees additive coverage over the prime field.
DeVos's question is whether one can always make both tests succeed by partitioning
the union of $p$ given bases.

Let $V$ have dimension $n\ge1$ over a field $k$ of characteristic $p>0$. We regard its vectors as
linear forms on $V^*$. All lists are labelled, so two occurrences of the same vector can be chosen
separately. Write
\[
 B(V)=\Sym(V)/(v^p:v\in V),\qquad
 P_S=\prod_{v\in S}v,\qquad T=n(p-1).
\]
In any basis $x_1,\ldots,x_n$ the ideal is $(x_1^p,\ldots,x_n^p)$. The only surviving monomial of
degree $T$ is $(x_1\cdots x_n)^{p-1}$. For a form $H$ of this degree put
\[
                     \tau(H)=[(x_1\cdots x_n)^{p-1}]H .
\]
As $B(V)_T$ is one-dimensional, a change of basis rescales $\tau$ by a nonzero scalar. A list $S$ of
length $T$ is an \emph{Alon--Tarsi basis} if $\tau(P_S)\ne0$. Equivalently, stacking $p-1$ copies of
its column matrix gives a square matrix of nonzero permanent. Each assignment contributing to the
coefficient occurs $((p-1)!)^n$ times in the permanent.

\begin{conj}
Every union of $p$ bases of $V$ is the disjoint union of a basis and an Alon--Tarsi basis.
\end{conj}

Alon, Linial and Meshulam \cite[Conjecture 4.3]{ALM} asked for an Alon--Tarsi basis among the
columns over $\F_p$. DeVos \cite{Matrix,Dev} asked in addition for the discarded columns to form a basis
and allowed any field of characteristic $p$. At $p=2$ either input basis can be discarded, since the
permanent equals the determinant.

Over $\F_p$, the subset sums of an Alon--Tarsi basis cover the whole space
\cite{ALM}. Indeed, set $x_i=X^{e_i}-1$ in the group algebra of $\F_p^n$.
These elements generate the algebra and satisfy $x_i^p=0$, giving an
identification with $B(V)$ by dimension. The linear part of $X^v-1$ is $v$.
At length $T$ only linear parts contribute to the product of these differences,
so a nonzero top coefficient gives a nonzero multiple of
$\prod_i x_i^{p-1}=\sum_{v\in V}X^v$. Expansion gives the assertion.

The difficulty is the complement. For instance, $x,x,y,y,x+y,x+y$ for independent $x,y$ in characteristic
three is a union of three bases. The product $x^2y^2$ survives but leaves two
parallel labels. Even when a suitable partition exists, the deleted basis may
have to draw labels from every input basis (Proposition~\ref{twoexamples}).

For a spanning list $M$ of nonzero vectors, call a basis $I\subseteq M$ a
\emph{successful deletion} if $P_{M\del I}\ne0$ in $B(V)$. When $|M|=pn$,
this is exactly the required partition. Whenever a successful deletion exists,
one can prescribe a single occurrence $v$ in it. Indeed if $v\notin I$ write
$v=\sum_{a\in I}\lambda_a a$. Then
\begin{equation}\label{singleexchange}
 0\ne P_{M\del I}=\sum_{a\in I}\lambda_a a P_{M\del(I\cup\{v\})}.
\end{equation}
A nonzero summand permits exchanging $a$ for $v$ in $I$, preserving both
independence and nonvanishing.

\subsection{Two dimension bounds}
\begin{thma}[Characteristic three]
Over every field of characteristic three, the strong conjecture holds for $n\le5$.
\end{thma}
\begin{thmb}[Rank three]
Over every field of prime characteristic, the strong conjecture holds for $n\le3$.
\end{thmb}

In either theorem the deleted basis may contain any one prescribed label by
\eqref{singleexchange}. The two proofs are independent. Theorem A
requires neither a lifting argument nor an enumeration of lists.

For Theorem A we first show that a counterexample of least dimension cannot
concentrate too many labels in a proper subspace. We then take a longest nonzero
product and exchange labels with its complement. If the complement is dependent,
these exchanges force a subspace carrying a basis on one side and a single circuit
with possible coloops on the other. The change of sign in a coordinate identity
makes a projection onto the circuit span have trace zero. This yields the
following criterion, valid beyond characteristic three.

\begin{quote}
\textbf{Trace criterion (Theorem~\ref{tracecriterion}).}
Let $p$ be odd. For a spanning list $M$ of at most $pn$ nonzero vectors, write
$b_W=|M\cap W|$, counting labels. A successful deletion exists if every nonzero
proper flat $W$ of dimension $w$ has $b_W\le 2w+1$, with $b_W\le 2w$ when $w>p+1$.
\end{quote}

Here a \emph{flat} is a subspace spanned by the labels it contains.
In dimension $n\ge4$, a counterexample has a subspace of codimension two
containing at least $n$ labels, or at least $n+1$ if no two labels are parallel
(Theorem~\ref{codimresult}). Duality with complementary multiplicities forces
at least $2n$ distinct directions in a counterexample of least dimension
(Theorem~\ref{galetheorem} and Corollary~\ref{fewdirections}).

\subsection{Orders of vanishing and large primes}
A basis deletes at most $\dim F$ labels from a flat $F$. Theorem~\ref{round}
turns this observation into an equivalent condition on a single polynomial.
One can even round each positive count $b_F$ down to the nearest integer
congruent to $1$ modulo $p$. Appendix~\ref{exchange} proves this by adapting
the rational exchanges of Wu and Yang \cite{WY}. Rounding preserves an entire
family of coefficients simultaneously.

Theorem B uses the unrounded condition. In rank three, view each direction as a line
in the dual projective plane with weight equal to its multiplicity. Only intersections
of total weight greater than $p$ impose incidence conditions. We prove that these
incidences lift modulo $p^2$ and use a logarithmic de Rham construction to obtain
the desired coefficient. For large primes, lifting a bounded number of directions
and then applying the rounded criterion gives two further results.

\begin{thmc}
Fix $n$ and $0<\eps<1$. For all sufficiently large primes $p$, every spanning list $M$ satisfying
\[
                   |M\cap F|\le (1-\eps)p\dim F\qquad(F\le V)
\]
has a successful deletion. In particular this holds for the union of any $m$ bases with $1\le
m\le(1-\eps)p$.
\end{thmc}

Thus, from $p$ bases, one may first discard any $\ceil{\eps p}$ whole bases and
then find a successful deletion in the remaining list for sufficiently large $p$.
The degree is now below $T$. The companion paper \cite{Sums} shows how additional
bases complete such a product to degree $T$, giving the sharp leading constant
for additive bases in fixed dimension.

\begin{thmd}
Fix $n$ and $0<\eps<1$. For all sufficiently large $p$, any counterexample in dimension $n$ contains
nested nonzero proper flats $D\subsetneq E$ and an integer $1\le j\le n-2$ with
\[
 jp-\eps p < |M\cap D|\le jp-(\dim E-\dim D)<jp< |M\cap E|<jp+\eps p.
\]
One may take $E$ minimal among flats of count greater than $jp$.
\end{thmd}

\begin{center}
\small
\begin{tabular}{@{}lp{.68\linewidth}@{}}
\toprule
Result & Where the argument is given\\
\midrule
Theorem A & Splitting, deficits and the trace criterion (Sections~\ref{splitting}--\ref{ternary}).\\
Further restrictions & Codimension two and duality (Sections~\ref{codimtwo} and~\ref{gale}).\\
Theorem B & Lemma~\ref{span}, partial lifting and heavy points (Sections~\ref{orders}--\ref{plane}).\\
Theorems C and D & Rounding, lifting and finite approximation (Sections~\ref{orders}--\ref{compression} and Appendix~\ref{exchange}).\\
Additional tests & Witness bases and flags (Section~\ref{tests}).\\
\bottomrule
\end{tabular}
\end{center}

For reference, $T=n(p-1)$ is the top degree, $P_S$ is a product on labels,
and $\tau$ extracts its top coefficient. For a flat $F$ we use the following notation.
\[
 \begin{array}{c|c|c|c}
 \text{count}&\text{dimension}&\text{quotient for }b_F>0&\text{rounded count}\\ \hline
 b_F=|M\cap F|& f_F=\dim F&q_F=\floor{(b_F-1)/p}&c_F=1+pq_F
 \end{array}
\]

\section{Tight subspaces and hyperplanes}\label{splitting}

\begin{lem}[Splitting at equality]\label{tightrestriction}
Let $M$ be a union of $p$ bases and let $F$ satisfy $b_F=p\dim F$.
Both the restriction to $F$ and the list outside $F$ projected to $V/F$ are
unions of $p$ bases. If both admit successful deletions, then so does $M$.
\end{lem}
\begin{proof}
Each input basis must meet $F$ in a basis, since the sum of their intersection
sizes is as large as possible. Their remaining labels give bases modulo $F$.
Combine the two deleted bases, lifting the quotient labels by their original
representatives. The resulting list is a basis by triangularity. In coordinates
beginning with a basis of $F$, the surviving product inside $F$ is a nonzero
multiple of its top monomial. Every further factor from $F$ kills it.
Consequently multiplication by the factors outside $F$ uses only their projections,
whose product is nonzero by assumption.
\end{proof}

\subsection{Two directions outside a hyperplane}\label{two}
The next reduction is reversible. It will give both a restriction on counterexamples and a way to
construct examples testing the lifting criterion.

\begin{prop}\label{eliminate}
Let $M$ be a union of $p$ bases. Suppose the occurrences outside a hyperplane $F$ have just two
directions. After rescaling write them as $a$ copies of $t$ and $b$ copies of $z-t$, with $0\ne z\in
F$. Replace them by $w=a+b-p$ copies of $z$. The resulting list $M'$ is a union of $p$ bases of $F$,
and $M$ has a successful deletion if and only if $M'$ does.
\end{prop}
\begin{proof}
Each basis uses one or both outside directions. Exactly $w$ use both. Drop a single outside member
or replace a pair by its sum to obtain the $p$ bases downstairs.

For a deletion upstairs let $i,j\in\{0,1\}$ record removal of $t,z-t$ respectively. We need
$i+j\ge1$. The coefficient contributed by the remaining outside factors is
\[
   [t^{p-1}]t^{a-i}(z-t)^{b-j}
      =(-1)^{p-1-a+i}\binom{b-j}{w+1-i-j}z^{w+1-i-j},
\]
interpreted as zero when the lower index is out of range. A successful deletion thus induces the
deletion of $i+j-1$ added copies of $z$ downstairs. The resulting removed vectors are a basis by
projection along one removed outside vector.

Conversely, if a successful deletion downstairs uses an added copy of $z$, replace it by both
outside directions. The binomial coefficient has $0\le w-1\le b-1<p$. If no added copy is used,
$w<p$ since $z^p=0$ in $B(F)$. Adjoin $t$ to the deletion when $b<p$ and $z-t$ when $b=p$. The
coefficient is a unit in either case and the deleted vectors form a basis.
\end{proof}

\section{The deficit of a proper subspace}\label{deficit}

Fix the field and suppose that $M$ is a counterexample of least dimension $n$. For $F\le V$
write $\delta(F)=p\dim F-b_F$, the \emph{deficit} of $F$. Use one fixed basis for each
top coefficient $\tau_F$ when comparing values. We establish the following restrictions
using minimality alone, without a lower bound on the dimension of a counterexample.

\begin{thm}\label{least}
The characteristic $p$ is odd. Every nonzero proper subspace $F$ has $\delta(F)\ge1$,
with $\delta(F)\ge2$ if $\dim F\ge2$. For $n\ge4$ every hyperplane has deficit
at least three and misses at least three distinct directions of $M$.
\end{thm}
\begin{proof}
In characteristic two deleting one input basis leaves the other. A nonzero proper subspace
of deficit zero splits the problem by Lemma~\ref{tightrestriction}, contradicting minimality.
In particular, when $n\ge4$, a single direction outside a hyperplane is impossible.
Each input basis must meet that direction, giving a line of deficit zero.
Two outside directions are excluded by
Proposition~\ref{eliminate} and minimality.

\casehead{Deficit one}
Suppose $V=F\oplus W$ with $\dim F=d\ge2$, $\dim W=s\ge1$ and $A=M\cap F$ of
size $pd-1$. Write the $ps+1$ outside vectors as $w_i+y_i$, where $w_i\in W$
is nonzero, $y_i\in F$ and $i\in C$. For every proper $U<W$ the projected count in $U$
is at most $p\dim U$, by strictness on $F+U$.

For $K\subseteq C$ of size $s+1$ spanning $W$ after projection, let $\sum_{i\in K}c_iw_i=0$ be its
unique relation up to scale and put
\[
              u_K=\sum_{i\in K}c_i y_i,\qquad
              t_K=\tau_W\left(\prod_{i\in C\del K}w_i\right).
\]
We claim that some $K$ has both $u_K\ne0$ and $t_K\ne0$. The outside vectors cannot all lie in a
complement of $F$ by their count. Some projected relation therefore lifts to a nonzero vector of
$F$. Choose $\ell\in F^*$ nonzero on that vector and form in $W\oplus kx$ the list
\[
                     (w_i+\ell(y_i)x)_{i\in C},\qquad
                     p-1\text{ copies of }x .
\]
The first group spans $W\oplus kx$ by our choice of $\ell$. On a subspace projecting
to $U<W$, we have at most $p\dim U$ labels of that group, and the copies of $x$
can contribute only if the dimension is $\dim U+1$. A complement of $kx$ contains at
most $ps$ labels, since it misses at least one of the first group. Thus the displayed
list splits into $p$ bases by matroid partition \cite{Ed}. Its rank $s+1$ is less than
$n$, so a successful deletion exists.

A successful deletion avoiding $x$ supplies the required $K$ by independence and extraction of
$x^{p-1}$. If the deletion uses $x$, the other deleted indices $J$ project to a basis of $W$. Subtract a
linear function of $w_i$ from the offsets $\ell(y_i)$ to obtain $a_i=0$ on $J$. This shear leaves
nonvanishing unchanged. The coefficient is now $\sum_{i\notin J}a_i t_{J\cup\{i\}}$. A nonzero
summand works since $a_i=\ell(u_{J\cup\{i\}})$ when $c_i=1$.

Augment $A$ by $u_K$. Strictness and Edmonds' theorem give $p$ bases of $F$. A successful deletion
there gives a $(d-1)$-set $I\subseteq A$ with $I\cup\{u_K\}$ a basis and $\tau_F(P_{A\del I})\ne0$.
Indeed require the deletion to contain the new occurrence by \eqref{singleexchange}
and call its other members $I$. Now $I\cup K$ is a basis upstairs with complementary
coefficient $\tau_F(P_{A\del I})t_K\ne0$ in the combined coordinates. Indeed the span
of $K$ meets $F$ in the line $ku_K$, and $P_{A\del I}$ already has top degree in $F$.

\casehead{Deficit two on a hyperplane}
Assume $n\ge4$, let $F$ be a hyperplane and set $d=n-1$. Suppose $A=M\cap F$ has
$pd-2$ labels. Normalize the $p+2$ outside vectors to $x+a_i$, $a_i\in F$.
Put $S=\sum_i a_i$. Choose two nonzero differences
\[
                     u=a_i-a_j,\qquad v=a_k-a_l
\]
on disjoint pairs so that $A$ augmented by $u,v$ is a union of $p$ bases. To justify the choice,
suppose first that the offsets have affine dimension at least two. Use a noncollinear triple
and a fourth index. Some pairing gives independent differences, since the three lines through
the vertices of a triangle parallel to the respective opposite sides have no common point
in odd characteristic. In this case each line gains at most one label.

Otherwise the offsets lie on an affine line, with no value occurring more than $p-1$ times.
Two disjoint unequal pairs exist by pairing two members of a largest repeated class with
outsiders, or choosing any four indices if all values are distinct. Their common difference
direction lies in $F$ and spans, with any outside vector, a plane containing all $p+2$
outside labels. The plane has deficit at least two by the preceding argument, so at most
$2p-2-(p+2)=p-4$ labels of $A$ lie on that direction. Thus the line counts hold in
both cases. In larger subspaces the deficit bound of two allows both new labels, giving
the required partition by \cite{Ed}.

For each basis $B\subseteq A$ let $\eta_s$ be the coordinate at $s\in B$ and set
\[
                        Q_B(g,g')=\tau_F(P_{A\del B}gg').
\]
Whenever $\eta_s(a_i)\ne\eta_s(a_j)$, swapping $s$ for the two outside vectors gives a basis
upstairs. Extracting $x^{p-1}$ in the remaining $p$ outside factors gives
\begin{equation}\label{levels}
                         Q_B(s,S-a_i-a_j)=0 .
\end{equation}
If $\eta_s(a_i)$ has at least two levels, the values $Q_B(s,a_i)$ are constant on each level by
comparison with a different level. For at least three levels all values agree. For two of sizes
$m,p+2-m$ with values $\alpha,\beta$, \eqref{levels} gives $(m-1)(\alpha-\beta)=0$. Thus different
values require a singleton level. In this case, if the pair defining $v$ crosses levels,
the disjoint pair defining $u$ avoids the singleton. Interchanging the pairs gives
\[
       \eta_s(v)\ne0\ \Longrightarrow\ Q_B(s,u)=0,\qquad
       \eta_s(u)\ne0\ \Longrightarrow\ Q_B(s,v)=0 .
\]
Expanding $v$ gives $Q_B(u,v)=0$.

By minimality there is a successful deletion in $A$ augmented by $u,v$. It cannot avoid both by the
last identity. If it uses just $v$, extend the other $d-1$ removed vectors to a basis $B$ of $A$ by
$s$, possible since $|A|>p(d-1)$. Then $\eta_s(v)\ne0$ but its complementary coefficient $Q_B(s,u)$
vanishes. The other choice is symmetric. If it uses both, the two differences are independent modulo
the other $d-2$ deleted vectors. Hence three offsets are affinely independent there. Replace $u,v$
in the deletion by those three outside vectors. This gives a basis upstairs, and exactly $p-1$
outside factors remain, so the complementary coefficient is the successful one in $F$. This last
contradiction proves the theorem.
\end{proof}

Appendix~\ref{saturated} strengthens the deficit-two analysis. In particular a least counterexample
of dimension four has at most one direction of multiplicity $p-1$, and all its planes have deficit
at least three.

\section{Exchanges and the trace of a projection}\label{ternary}
A longest nonzero product need not come with an independent complement. We choose one
whose complement has largest rank. Differentiating its annihilating relations then
identifies a subspace in which the two parts can exchange labels. The key case is when
one part restricts to a basis of that subspace and the other has just one dependence.

\begin{thm}[Trace criterion]\label{tracecriterion}
Let $p$ be odd and let $M$ be a spanning list of nonzero vectors with $|M|\le pn$.
For each nonzero proper flat $W$ let $w=\dim W$ and let $b_W$ count the labels of
$M$ in $W$, with multiplicities. Suppose
\[
 b_W\le 2w+1,\qquad \text{and}\qquad b_W\le 2w\quad\text{if }w>p+1.
\]
Then $M$ has a successful deletion.
\end{thm}

\subsection{The exchange identity}
We work under the hypotheses of Theorem~\ref{tracecriterion} until its proof is complete.
Choose $S\subseteq M$ with $P_S\ne0$ in $B(V)$, maximizing first $d=|S|$ and
then the rank $r$ of $I=M\del S$. If $I$ is independent, extend it inside $M$
to a basis. The product left over divides $P_S$, so this succeeds. Suppose instead
that the complement is dependent and put $\delta=|I|-r\ge1$.

Every $c\in I$ satisfies $cP_S=0$ by maximality. Thus $H=\Span I$ is proper.
Indeed, if every variable kills $P_S$, each surviving monomial must have exponent
$p-1$ in every variable. This gives $d=T$ and $|I|\le n$, inconsistent with a
dependent spanning list. Fix a linear functional $\Lambda$ on $B(V)_d$ with
$\Lambda(P_S)\ne0$.

A coloop of a list is a label whose removal lowers its rank. For a non-coloop
$c\in I$ allow an exchange with $a\in S$ whenever
$\Lambda(cP_{S\del\{a\}})\ne0$. Keep the same $\Lambda$ throughout. Call each
pair $(S,I)$ reached by these exchanges a \emph{state}, including the initial pair.

\begin{lem}[Exchange identity]\label{statelemma}
Every exchange is reversible. At every state the pair remains extremal, with
the same $d$, $r$ and $H=\Span I$. For every $c\in I$,
\begin{equation}\label{exchangeidentity}
 c\,\Lambda(P_S)+\sum_{a\in S}a\,\Lambda(cP_{S\del\{a\}})=0 .
\end{equation}
In particular every non-coloop of $I$ has an exchange partner.
\end{lem}
\begin{proof}
At an extremal pair, exchanging $c$ for $a$ preserves the size and nonvanishing of the
product. Since $I\del\{c\}$ spans $H$, an $a$ outside $H$ would increase the rank of
the complement. Thus $a\in H$, the new pair has the same $d$ and $r$, and $a$ is a
non-coloop of the new complement. The reverse exchange is allowed because
$\Lambda(P_S)\ne0$. Induction gives the assertion for every state.

Every constant derivation descends to $B(V)$ in characteristic $p$. Differentiate
$cP_S=0$ in the direction of an arbitrary element of $V^*$ and apply $\Lambda$ to
obtain \eqref{exchangeidentity}. Since $c\ne0$, some term in the sum is nonzero.
\end{proof}

\subsection{The subspace of exchanged labels}
Let $Y$ be the set of labels exchanged along any sequence starting from the initial
state. Put $W=\Span Y$ and $w=\dim W$. Since $\delta\ge1$, $I$ has a circuit,
a minimally dependent sublist. Each member of the circuit is a non-coloop, so it has
a partner by Lemma~\ref{statelemma}. In particular $Y$ is nonempty and $0<W\le H<V$.

\begin{lem}\label{statespan}
At every state the lists $A=S\cap Y$ and $B=I\cap Y$ both span $W$. Moreover
$\delta=1$, $w\le p+1$, $A$ is a basis of $W$, and $B$ has exactly one circuit.
\end{lem}
\begin{proof}
For an exchange of $c$ with $a$, identity \eqref{exchangeidentity} expresses $c$
in the span of $S\cap Y$, since every nonzero summand supplies an exchange.
The reverse exchange gives the converse inclusion of spans. On the other side,
$c$ belongs to a circuit of $I$. Every label of this circuit is a non-coloop and
hence lies in $Y$. Thus removing $c$ preserves the span of $I\cap Y$, and the
same holds in reverse for $a$. Both spans are invariant, and each label of $Y$
occurs on both sides at some states. The two spans are therefore equal to $W$.

Every member of $I\del Y$ is a coloop, so $|I\del Y|=r-w$ and $|I\cap Y|=w+\delta$.
Consequently
\[
          2w+\delta\le |S\cap Y|+|I\cap Y|=|Y|\le b_W .
\]
The flat bounds force $w\le p+1$, $\delta=1$ and $|A|=w$. Now $B$ has $w+1$
labels and rank $w$, so the support of its unique relation up to scale is its
only circuit.
\end{proof}

\subsection{Two signs and a trace}
At each state write $J$ for this circuit and put $C=\Span J$, $L=B\del J$.
Let $\pi$ be the projection onto $C$ in the decomposition $W=C\oplus\Span L$.
For $a\in A$ let $\eta_a$ be its coordinate functional in $A$ and put
\[
             F_a(x)=\frac{\Lambda(xP_{S\del\{a\}})}{\Lambda(P_S)}
                  \qquad(x\in W).
\]

\begin{lem}[Sign change]\label{tracesign}
At each state $F_a|_C=-\eta_a|_C$ and $\eta_a(\pi a)=0$ for every $a\in A$.
If $c\in J$ is exchanged with $a$, then $F_a|_{C'}=+\eta_a|_{C'}$ on
the new circuit span $C'$. Consequently $\dim C=p$ and $w=p+1$.
\end{lem}
\begin{proof}
Applying $\eta_a$ to \eqref{exchangeidentity} for $c\in J$, with all nonzero
summands in $Y$, gives
\begin{equation}\label{minussign}
                    F_a|_C=-\eta_a|_C .
\end{equation}
As $F_a(a)=\eta_a(a)=1$ and $p$ is odd, no $a\in A$ lies in $C$.

If $\eta_a$ vanishes on $C$ then $\eta_a(\pi a)=0$. Otherwise take any
$c\in J$ with $\eta_a(c)\ne0$. By \eqref{minussign} we can exchange $a$ and $c$.
Use primes for the resulting state. Since $A'=(A\del\{a\})\cup\{c\}$,
\[
        F'_c=F_a/F_a(c),\qquad \eta'_c=\eta_a/\eta_a(c).
\]
By \eqref{minussign} at the new state, $F_a|_{C'}=+\eta_a|_{C'}$. Hence
$\eta_a$ vanishes on $C\cap C'$ since $p$ is odd. To see that $\pi a$ lies in
this intersection, expand $a$ in the basis $B\del\{c\}$. The support of the
expansion is exactly $J'\del\{a\}$. Projection keeps just its terms from
$J\del\{c\}$, all of which also belong to $J'$. Hence $\eta_a(\pi a)=0$.

Taking the trace in the basis $A$ gives
\[
              (\dim C)\,1_k=\operatorname{tr}\pi
                         =\sum_{a\in A}\eta_a(\pi a)=0 .
\]
The list has no zero vector, and $C$ misses $A$. Thus $0<\dim C<w\le p+1$.
It follows that $\dim C=p$ and $w=p+1$ at every state.
\end{proof}

\begin{lem}[The remaining circuit]\label{traceend}
At each state the unique label of $L$ has full support in $A$, whereas every
label of $J$ has support exactly two in $A$.
\end{lem}
\begin{proof}
By Lemma~\ref{tracesign}, $|J|=w$ and $L$ consists of a single coloop $b$ of $B$.
Since $1-\pi$ has image $kb$ and all its diagonal entries are one, $b$ has
full support in $A$. Fix $a\in A$. Some label in $J$ has nonzero $a$-coordinate,
for otherwise $C=\Span(A\del\{a\})$ would contain members of $A$, contrary to
\eqref{minussign}. At least two labels have nonzero $a$-coordinate by the
circuit relation.

Choose such a $c\in J$ and exchange it with $a$.
Since $a\notin C$, its expansion in $B\del\{c\}$ uses $b$. Hence $J'$ consists
of $a,b$ and $w-2$ old members of $J$. By the sign change, each of those old
members lies in $C\cap C'$ and has zero $a$-coordinate. Thus each coordinate
occurs on exactly two members of $J$. The coordinate matrix has $2w$ nonzero
entries. Each of the $w$ columns has support at least two, since no member of
$A$ lies in $C$. Equality holds in every column.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{tracecriterion}]
Exchange $c\in J$ with $a\in A$ as in Lemma~\ref{traceend}. The new coloop
of $B'$ lies in $J\del\{c\}$ because $a,b\in J'$. It had support two in $A$.
Solving for $a$ uses only $c$ and one other basis vector. Thus the new coloop
has support at most three in $A'$, contradicting full support $w=p+1\ge4$.
This excludes a dependent complement in our extremal pair and proves the theorem.
\end{proof}

\subsection{Characteristic three}
\begin{proof}[Proof of Theorem A]
If a counterexample of dimension at most five exists over a fixed field of
characteristic three, take one of least dimension. By Theorem~\ref{least}
the nonzero proper flats satisfy
\[
 \begin{array}{c|rrrr}
 w&1&2&3&4\\ \hline
 \text{upper bound on }b_W&2&4&7&9\\
 2w+1&3&5&7&9
 \end{array}
\]
since a proper four-space must be a hyperplane. Theorem~\ref{tracecriterion}
gives a successful deletion, a contradiction. A prescribed label can be included
by \eqref{singleexchange}.
\end{proof}

This argument is independent of the lifting theorem. In particular, in dimensions
at most three even the strict inequality $b_W<3w$ on nonzero proper flats would
have sufficed for the trace criterion.

\subsection*{When all three bases are needed}
\begin{prop}\label{twoexamples}
Over any field of characteristic three there are at least two inequivalent triples of
bases in dimension four for which every successful deletion meets all three
bases. For each triple below there are exactly $60$ successful deletions, with
$20$ for each choice of the basis supplying two labels.
\end{prop}
\begin{proof}
Use the four variables $x,w,u,v$ as the vertices of a tree. For each edge
$ij$ let $B_{ij}$ consist of the two diagonals $i+j,i-j$ and the other two
variables. The star and the path give
\[
                 (B_{uv},B_{xv},B_{wv}),\qquad
                 (B_{uv},B_{xv},B_{xw}).
\]
Their pairwise projective intersection sizes are respectively $\{1,1,1\}$
and $\{0,1,1\}$.

Suppose both diagonals of an edge survive. Removing the edge splits the
tree in two. On a side with $s$ vertices the original list contains $3s-1$
factors supported entirely there. The two other bases contribute $s$ each
and the crossing basis contributes $s-1$. A deleted basis avoiding the two
diagonals takes exactly $s$ on that side, leaving $2s-1$. The product
$i^2-j^2$ of the surviving diagonals cannot supply the missing degree one
on each side. Thus a successful deletion takes at least one diagonal per edge.

Fix the basis supplying two labels. If we delete one diagonal per edge and
one coordinate from this basis, there are $2^3\cdot2=16$ choices. Root the
tree at the deleted coordinate. Eliminating leaves proves that the deleted
vectors form a basis. A vertex of degree $d$ has $3-d$ surviving coordinate
factors, one fewer at the root. Hence it must be chosen from precisely as
many remaining diagonals as it has children. From the leaves upwards, the
unique choice is the endpoint nearer the root on each edge. Its coefficient
is $\pm1$.

Alternatively delete both diagonals of the chosen edge and one on each
other edge. There are $2^2=4$ choices. The doubled pair spans its two
endpoints. Remove that edge and root the two resulting trees at those
endpoints. Again leaf elimination proves independence. Each vertex now
needs $d-1$ contributions from surviving diagonals, exactly its number of
children. The same unique choice gives coefficient $\pm1$. This accounts
for all $16+4$ deletions of the prescribed pattern.
\end{proof}

\section{A bound in codimension two}\label{codimtwo}
The trace criterion uses counts in every dimension. Our next criterion only
tests subspaces of codimension two.

\begin{thm}\label{codimresult}
Let $M$ be a union of $p$ bases in dimension $n\ge4$ admitting no successful deletion.
Then some subspace of codimension two contains at least $n$ labels of $M$.
If $M$ is simple, meaning that no two labels are proportional, the lower bound
increases to $n+1$.
\end{thm}

We argue by contradiction. An extremal product will give a hyperplane $H$ and a
nonzero functional $\phi$ on an ordinary symmetric power of $H$. We shall force
$\phi$ to vanish by testing it on derivatives of products. In the simple case
a correction by point evaluations will be needed before this test works.

Put $h=p-1$. For $p=2$, delete an input basis and use the other. Assume $p$ odd. Suppose no successful
deletion exists and each codimension-two subspace contains at most $b_0$ labels,
where $b_0=n$ if $M$ is simple and $b_0=n-1$ otherwise. Every subspace of rank $j\le n-2$ contains at most
$b_0-(n-2-j)$ labels, since we can raise its dimension to $n-2$ by adjoining
one new label at each step.

\subsection{A functional on a hyperplane}
Choose $S$ with $P_S\ne0$ in $B(V)$, maximizing first $|S|$ and then the rank of
$I=M\del S$. Set $t=T-|S|$, so $|I|=n+t$, and write
\[
 H=\Span I,\qquad D_0=M\cap H,\qquad A=S\cap H,\qquad R=M\del H,\qquad k_0=|A|.
\]

\begin{lem}[Residual hyperplane]\label{residualH}
The space $H$ is a hyperplane, $0\le t\le h$ and $k_0<h\dim H$.
For any $z\notin H$, the functional
\[
 \phi\colon\Sym^{k_0} H\longrightarrow k,\qquad
                   \phi(P)=\tau(PP_R z^t)
\]
satisfies $\phi(P_A)\ne0$.
\end{lem}
\begin{proof}
The space $H$ is proper. If $t=0$, this follows from the failure of every
basis deletion. If $t>0$, every label of $I$ kills $P_S$ whereas the only
nonzero homogeneous elements killed by $V$ have degree $T$.

In fact $\dim H=n-1$. By the counts the only alternative is $b_0=n$, $t=0$ and $I=M\cap H$ of rank
$n-2$. Take a non-coloop $v$ of $I$. For every $a\in S$, the product $vP_{S\del\{a\}}$ vanishes,
since otherwise exchanging $a$ with $v$ increases the rank of $I$. Choosing a derivative $D$ with
$D(v)=1$ gives $0=D(vP_S)=P_S$, impossible.

The annihilation by $H$ implies that $P_S$ is a nonzero multiple of
$\operatorname{top}_H z^{h-t}$, where $\operatorname{top}_H$ denotes the top
monomial in any fixed basis of $H$. Hence $0\le t\le h$ and $\phi(P_A)\ne0$.
Since $|D_0|\le p(n-1)$, we get $k_0=|D_0|-n-t\le h(n-1)-1-t$.
\end{proof}

Fix such a $z$. For $u\in H^*$ extend $u$ by zero on $z$, and put
$L_u=\phi\circ\partial_u$ on $\Sym^{k_0+1}H$. Here $\partial_u$ is the
constant derivation sending $x$ to $u(x)$. For $U\subseteq D_0$ of size
$k_0+1$ put $J=D_0\del U$. Thus $|J|=n+t-1$.

\begin{lem}[Spanning complements]\label{goodderivatives}
If $J$ spans $H$, then $L_u(P_U)=0$ for all $u\in H^*$.
\end{lem}
\begin{proof}
The product $P_U P_R z^t$ has degree $T+1$, so its derivative is zero in
$B(V)$. Every term differentiating $a\in R$ vanishes, since $P_U P_{R\del\{a\}}$ has a spanning
complement $J\cup\{a\}$ and has the maximum size $|S|$. Nonvanishing would contradict the choice
of $S$, since $I$ has smaller rank. The remaining term gives the assertion.
\end{proof}

We record two elementary facts. First, if $|D_0|-(j-1)>b_0$, the products of
$j$ distinct labels of $D_0$ span $\Sym^j H$. Expand one factor at a time in
unused labels. Even at the last step the remaining labels span $H$ by the count.
Second, for any functional $\psi$ on $\Sym^{k_0}H$, vanishing of all
$\psi\circ\partial_u$ implies $\psi=0$. In fact $k_0<h\dim H$, so every
monomial of degree $k_0$ has some exponent at most $p-2$. Increase that exponent
by one and differentiate in the same variable to recover a nonzero multiple of
the original monomial.

\subsection{Complements that fail to span}
Since constant derivations commute, every $Q'\in\Sym^{k_0+2}H$ satisfies
\begin{equation}\label{dersym}
 L_u(\partial_v Q')=L_v(\partial_u Q')\qquad(u,v\in H^*).
\end{equation}
This symmetry holds for any choice of $\phi$. It gives a test for the
remaining products once the ones with spanning complement have been handled.

\begin{lem}[Proportionality]\label{exceptionalU}
Let $Y_J$ be the span of the non-coloops of $J$. Suppose $L_u$ vanishes, for
all $u$, on every product obtained from $P_U$ by replacing one of its labels
by a non-coloop of $J$. Then for all $u,v\in H^*$,
\begin{equation}\label{proportional}
 v(y)L_u(P_U)=u(y)L_v(P_U)\qquad(y\in Y_J).
\end{equation}
In particular, if $\dim Y_J\ge2$ then $L_u(P_U)=0$ for all $u$.
\end{lem}
\begin{proof}
Insert $Q'=yP_U$ into \eqref{dersym}. By linearity and the hypothesis, all
terms differentiating a factor of $P_U$ vanish. This gives
\eqref{proportional}. If the functional $u\mapsto L_u(P_U)$ is nonzero, it
must be proportional to evaluation at every nonzero $y\in Y_J$.
\end{proof}

\begin{lem}\label{manyomitted}
The inequality $n+t-1\ge b_0$ is impossible.
\end{lem}
\begin{proof}
Suppose $n+t-1\ge b_0$. If $J$ fails to span $H$, the counts force equality,
and $J$ consists of all $b_0$ labels in a hyperplane $K$ of $H$. Removing
any non-coloop of $J$ and adding any label of $U$ gives a spanning complement.
Thus Lemmas~\ref{goodderivatives} and~\ref{exceptionalU} apply. Since
$|J|>\dim K$, there is a circuit in $J$. In the simple case it spans at least
two dimensions, so all $L_u(P_U)$ vanish.

\casehead{A possible parallel pair}
If $b_0=n-1$, there is a unique repeated direction in $M$, of multiplicity two.
Indeed $M$ is then nonsimple, and the counts on lines and planes are at most two
and three. Write $x$ for a representative of that direction. If \eqref{proportional}
leaves a nonzero value, $J$ must contain both copies of $x$, and the functional is proportional to
$u\mapsto u(x)$. We may suppose $x\in H$ and $t=0$.

For all $u$, $L_u$ vanishes on $x\Sym^{k_0}H$. To see this, reserve one copy of $x$ and expand the
other $k_0$ factors in unused labels. The last step has at least $n$ choices spanning $H$, and the
resulting complementary lists cannot contain the pair. Choose $u_0(x)=1$. In coordinates
consisting of $x$ and a basis of $\ker u_0$, monomials missing $x$ are also killed by $L_{u_0}$,
by differentiation. Hence $L_{u_0}=0$, which kills every remaining proportional functional in
\eqref{proportional}.

We have proved $L_u(P_U)=0$ for every $U$ of size $k_0+1$. Since
$|D_0|-k_0=n+t>b_0$, the spanning observation gives $L_u=0$ for every $u$.
The derivative test then gives $\phi=0$, contradicting Lemma~\ref{residualH}.
\end{proof}

\subsection{The correction in the simple case}
By Lemma~\ref{manyomitted} we are left with $b_0=n$, $M$ simple and $t=0$.
In this case each complementary list $J$ has $n-1$ labels. We first deal with
hyperplanes of $H$ containing exactly $n$ labels.

\begin{lem}[Local correction]\label{localcorrect}
For each hyperplane $K<H$ with $|D_0\cap K|=n$, put $N=D_0\cap K$ and
$R_K=P_{D_0\del N}$. There is a scalar $c_K$ such that
\[
             L_u(xR_K)=c_Ku(x)
   \qquad\text{for every non-coloop }x\text{ of }N\text{ and every }u\in H^* .
\]
\end{lem}
\begin{proof}
Define a linear map $B_K:K\to H$ by
\[
 u(B_K(x))=L_u(xR_K).
\]
The count on smaller subspaces forces $N$ to span $K$, so only finitely many such $K$ occur. Fix a
non-coloop $x$ of $N$. The list $N\del\{x\}$ has a unique circuit, with span $Y_x$ of dimension at
least two. Apply \eqref{dersym} to $yxR_K$ for $y\in Y_x$. Terms differentiating
$R_K$ vanish by Lemma~\ref{goodderivatives} after expanding $y$ in the circuit.
Indeed removing $x$ and any circuit member from $N$ leaves a basis of $K$, and the
omitted outside factor completes it to $H$. The remaining identity, written as
an equality of alternating tensors, is
\[
 y\wedge B_K(x)+x\wedge B_K(y)=0 .
\]
If $x\in Y_x$, set $y=x$ and use odd characteristic. Otherwise reduce modulo $kx$ and use two
independent images of $y$. In either case $B_K(x)=c_x x$. The scalars for two labels agree
whenever removing them leaves a basis of $K$. Indeed, if $y$ is the second
label, it belongs to the circuit of $N\del\{x\}$, so the identity gives
$(c_y-c_x)x\wedge y=0$ and simplicity gives $c_x=c_y$.

Join two non-coloops when removing them leaves a basis. This graph is connected.
The two-dimensional relation space of $N$ gives a nonzero coordinate functional
for each non-coloop. Two such functionals are independent exactly when the two
labels are adjacent. These functionals span the dual relation space, so the graph
is complete multipartite with at least two parts. Hence there is a common
scalar $c_K$.
\end{proof}

\begin{lem}[Corrected functional]\label{corrected}
There is a functional $\widetilde\phi$ on $\Sym^{k_0}H$ with
$\widetilde\phi(P_A)=\phi(P_A)$ such that $\widetilde L_u=\widetilde\phi\circ
\partial_u$ vanishes on every product of $k_0+1$ distinct labels of $D_0$.
\end{lem}
\begin{proof}
For each $K$ of Lemma~\ref{localcorrect} choose $\lambda_K\in H^*$ with kernel $K$
and set
\[
 \widetilde\phi(P)=\phi(P)-\sum_K c_K P(\lambda_K)/R_K(\lambda_K).
\]
Each denominator is nonzero. We use the ordinary symmetric power so that these
evaluations are defined. The symmetry \eqref{dersym} holds for $\widetilde L$.
Since $I$ spans $H$ and $|I|=n$, it cannot contain all $n$ labels of $N$.
Thus $A$ meets every such $K$, and $\widetilde\phi(P_A)=\phi(P_A)\ne0$.

Every $U$ of size $k_0+1$ meets $N$, since $|D_0\del N|=k_0$. Evaluation of $\partial_u P_U$ at
$\lambda_K$ can contribute only when $U$ meets $N$ in exactly one label $x$. Then $J=N\del\{x\}$.
Thus products with spanning complement are still killed. If $J$ spans a hyperplane
$K$ containing $n$ labels, this $K$ is the only possible contributor. Here
$x$ is a non-coloop of $N$, $P_U=xR_K$ and the correction subtracts precisely
$c_Ku(x)=L_u(P_U)$ by Lemma~\ref{localcorrect}.

For $J$ of rank $n-2$ whose span contains just $n-1$ labels, exchanging a non-coloop
with any label of $U$ gives a spanning complement. Lemma~\ref{exceptionalU} applies to
the adjusted functionals and gives zero by simplicity. For rank $n-3$, the span of
$J$ contains exactly $n-1$ labels by the bound on smaller subspaces. The same lemma
applies because adding one outside label after removing a non-coloop raises the rank
to $n-2$, already handled. Lower ranks are excluded by counting.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{codimresult}]
We have reduced to the simple case with $t=0$. Although Lemma~\ref{corrected}
gives vanishing on all labelled products of degree $k_0+1$, the spanning
observation only applies in degree $k_0$, since $|D_0|-(k_0-1)=n+1$.
We must therefore check $\widetilde L_u(yP_B)=0$ for every $k_0$-set
$B\subseteq D_0$ and $y\in H$.

If $D_0\del B$ spans $H$, expand $y$ in its labels and use Lemma~\ref{corrected}.
Otherwise $D_0\del B$ is some $N$ of Lemma~\ref{localcorrect}. Apply
\eqref{dersym} with the corrected functionals to $xyP_B$ for a non-coloop
$x$ of $N$. The term $xP_B$ is killed, and $xyP_{B\del\{a\}}$ is killed by
expanding $y$ in $(N\del\{x\})\cup\{a\}$, a spanning list disjoint from the labels of
$xP_{B\del\{a\}}$. This leaves
\[
             v(x)\widetilde L_u(yP_B)=u(x)\widetilde L_v(yP_B).
\]
As in \eqref{proportional}, this forces $\widetilde L_u(yP_B)=0$ since the non-coloops span at
least two dimensions. Hence all $\widetilde L_u$ vanish, forcing
$\widetilde\phi=0$ by the derivative test. This contradicts
$\widetilde\phi(P_A)=\phi(P_A)\ne0$.
\end{proof}

\section{Complementary multiplicities}\label{gale}
There is a duality for successful deletions. It combines ordinary matroid
duality on the directions with a change of multiplicities.

Let $M$ be a union of $p$ bases. After rescaling its labels, write it as $b_i$
copies of $a_i$ for $i=1,\ldots,m$, where the $a_i$ represent the distinct
directions. Let $g_i$ be the $i$th coordinate functional on the relation space
$D=\ker[a_1\ \cdots\ a_m]$, of dimension $\ell=m-n$. Define
\[
              M^\perp=\bigsqcup_{i=1}^m
                     \{\underbrace{g_i,\ldots,g_i}_{p-b_i\ \text{copies}}\}
                     \quad\text{in }D^* .
\]
A zero multiplicity contributes no label. On both sides we record a deleted
basis by its index set, ignoring the choice among copies with the same index.
Different indices remain distinct even if their $g_i$ are proportional.

\begin{thm}[Complementary multiplicities]\label{galetheorem}
The list $M^\perp$ is a union of $p$ bases of $D^*$. The map $I\mapsto I^c$
is a bijection between the successful deletion index sets of $M$ and $M^\perp$.
\end{thm}

\begin{proof}
Put $h=p-1$. We allow the empty basis in dimension zero.
\casehead{Density} Let $r_A,r_G$ denote the ranks of the two configurations. For each index subset $J$,
\[
 r_G(J)=|J|-n+r_A(J^c),\qquad
 \sum_{i\in J}(p-b_i)=p|J|-pn+\sum_{i\notin J}b_i\le p\,r_G(J).
\]
The rank formula follows by counting relations supported on $J^c$. Thus the new list also splits
into $p$ bases by matroid partition \cite{Ed}, and no zero vector has positive multiplicity. Complementary
index sets are bases on opposite sides.

\casehead{Coefficient}
A deleted basis $I$ on the first side leaves exponents $e_i=b_i-\one_{i\in I}$.
If some $e_i=p$, success is impossible and the complementary basis cannot
be chosen on the other side. Otherwise $0\le e_i\le h$ and
\[
 h-e_i=(p-b_i)-\one_{i\in I^c}.
\]
We claim the top coefficients for exponents $e_i$ and $h-e_i$ are simultaneously nonzero. Use
coordinates $[I_n\mid C]$ on the original configuration and $[-C^T\mid I_\ell]$ on the other, with
the same ordering. Split $e=(\alpha,\beta)$ and put $u=h\one-\alpha$. The two top coefficients are
\[
 [x^u]\prod_j\left(\sum_i C_{ij}x_i\right)^{\beta_j},
 \qquad
 [y^\beta]\prod_i\left(-\sum_j C_{ij}y_j\right)^{u_i}.
\]
Termwise multinomial expansion with row sums $u$ and column sums $\beta$
gives the first as the second times
\[
                (-1)^{|u|}\frac{\prod_j\beta_j!}{\prod_i u_i!}.
\]
Indeed, clearing the factorials gives an identity of integer multinomial sums
before reduction. The multiplier is a unit since all indices are below $p$.
The calculation is reversible, proving the theorem.
\end{proof}

\begin{cor}\label{fewdirections}
A union of $p$ bases with at most $n+3$ distinct directions admits a successful deletion.
In characteristic three the bound rises to $n+5$. Over any fixed field a counterexample of
least dimension $n$ must have $n\ge4$ and at least $2n$ distinct directions.
\end{cor}
\begin{proof}
The complementary list has dimension $m-n$. Use Theorem A in characteristic
three and Theorem B, proved below, in general. The latter theorem also gives $n\ge4$
for any counterexample. If $m<2n$, then $m-n<n$ and minimality settles the
complementary list.
\end{proof}

\section{A polynomial criterion for deleting a basis}\label{orders}
Choose one representative $z$ of each direction in a spanning list $M$ of nonzero vectors.
Rescale each label to its representative. This changes the products under consideration only
by nonzero scalars. Write $Z$ for the set of representatives, $b_z$ for their multiplicities,
$N=|M|$ and
\[
     b_F=\sum_{z\in Z\cap F}b_z,\qquad f_F=\dim F,\qquad
     q_F=\floor{(b_F-1)/p},\qquad c_F=1+pq_F .
\]
A \emph{flat} is a subspace spanned by the directions it contains. It is \emph{connected} if these
directions cannot be partitioned into two nonempty sets whose spans are in direct sum. Let $\CC$ be
the nonzero, proper, connected flats. Denote by $\nu_F(H)$ the order in the ideal generated by $F$.
In coordinates beginning with a basis of $F$ this is the least total degree in the first $f_F$
variables. It is additive on products, by multiplication of the lowest homogeneous parts. We take
$\nu_F(0)=\infty$.

\begin{thm}[Rounded orders]\label{round}
Suppose $N\le pn$. The following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $M$ has a successful deletion.
\item Some homogeneous $H$ of degree $T$ has $\tau(H)\ne0$ and $\nu_F(H)+f_F\ge b_F$ for all $F\in\CC$.
\item Some homogeneous $H$ of degree $T$ has $\tau(H)\ne0$ and
\begin{equation}\label{rounded}
                 \nu_F(H)+f_F\ge c_F\qquad(F\in\CC).
\end{equation}
\end{enumerate}
In particular the inequalities for $b_F\le p$ impose no condition in \textup{(iii)}.
\end{thm}

For example, in rank three with $b_F\le p f_F$, a plane of count $p+1$ and one of count $2p$ impose
exactly the same rounded order $p-1$. At count $p$ the required order drops to zero. This jump is
the source of the two nearby counts in Theorem D.

\begin{lem}[Complements of bases]\label{span}
In degree $N-n$ the forms with $\nu_F(H)+f_F\ge b_F$ on $\CC$ constitute the space
\[
         \cM_b=\Span_k\left\{P_M/P_I: I\subseteq M\text{ a basis}\right\}.
\]
\end{lem}
\begin{proof}
Independence gives the inclusion from right to left. Orders on the connected components of a flat
add as lower bounds, by using disjoint coordinate blocks. Thus the inequalities hold on all proper
flats, on $V$ by degree, and on any subspace by taking the span of its labels.

Induct on $N$, starting with a basis. If $z$ is repeated, its line forces divisibility by $z$.
Divide and delete one copy. The inequalities persist, since division lowers the order precisely on
the subspaces containing $z$.

If there are no repetitions and $N>n$, choose $z$ whose deletion still spans. Reduce $H$
modulo $z$. For a subspace in $V/\langle z\rangle$, the count and the dimension are both one
less than those of its inverse image. Reduction cannot lower the required order, and the degree
$(N-1)-(n-1)$ is unchanged. Thus induction applies to the contracted list. Lift the resulting combination of complementary products using the original factors, with
$z$ in each deleted basis. Subtract it from $H$. The remainder still satisfies the inequalities and
is divisible by $z$, so the deletion step finishes the induction.
\end{proof}

The next result identifies which coefficients the rounding preserves. It needs no density hypothesis.
\begin{thm}[Simultaneous preservation]\label{preservation}
Suppose $p\mid N$. In degree $N-n$ let $\cR_b$ be the space defined by \eqref{rounded}. There is a
linear retraction $\Pi:\cR_b\to\cM_b$ such that in every basis $x_1,\ldots,x_n$
\[
 [x^\alpha]\Pi(H)=[x^\alpha]H
 \quad\text{whenever}\quad \alpha_i\equiv-1\pmod p\quad(1\le i\le n).
\]
At $N=pn$ the sole coefficient in this assertion is $\tau$.
\end{thm}

We give the algebraic proof in Appendix~\ref{exchange}. Its key calculation is short. In a basis
adapted to $F$, a monomial with $a$ factors in $F$ starts the exchange with parameter sum
$\lambda_F+a+f_F$. The target sum is $\lambda_F+b_F$. Moving factors into $F$ can introduce only
denominators
\[
                   \lambda_F+j,\qquad a+f_F\le j<b_F .
\]
For $a+f_F\ge c_F$ none vanishes at $\lambda=0$. Uniqueness allows a different order of exchanges
for each flat.

\begin{proof}[Proof of Theorem~\ref{round}]
A surviving product can be multiplied to a form of nonzero top coefficient. Choose a surviving
monomial and multiply by its complementary monomial of degree at most $T$. A basis uses at most
$f_F$ occurrences in $F$, so this proves \textup{(i)}$\Rightarrow$\textup{(ii)}. The next
implication is immediate. At $N=pn$, Theorem~\ref{preservation} and Lemma~\ref{span} give
\textup{(iii)}$\Rightarrow$\textup{(i)}.

For $N<pn$ add $pn-N$ directions successively over an infinite extension, each outside every proper
span of earlier labels. In a proper flat containing a new direction, the last such direction is a
coloop, that is, it lies outside the span of the other directions there. Consequently the only new
connected proper flats are singleton directions of weight one. The same $H$ works. Intersect the
successful deletion of the enlarged list with $M$ and extend this independent set to a basis of $M$.
Its complement divides the surviving product. Nonvanishing for this choice of original labels
descends to $k$.
\end{proof}

We will usually have the density bounds
\begin{equation}\label{density}
                          b_F\le p f_F\qquad (F\le V).
\end{equation}
By Edmonds' partition theorem \cite{Ed}, these say that $M$ is a union of $p$ independent lists,
which are bases when $N=pn$. The inequalities and all coefficient tests above are unchanged by
scalar extension. For subspace counts this follows by taking spans of sublists.

\begin{cor}[Changing the list]\label{change}
Suppose $N\le pn$. Let a second spanning list of length at most $pn$ admit a successful deletion. If
for each $F\in\CC$ of count $b_F>p$ there is a subspace $G\subseteq F$ whose count $b^*_G$ in the
second list satisfies
\begin{equation}\label{mark}
                       b^*_G+f_F-f_G\ge c_F ,
\end{equation}
then $M$ admits a successful deletion.
\end{cor}
\begin{proof}
Complete the second surviving product to a form $H$ of nonzero top coefficient. Then
$\nu_F(H)\ge\nu_G(H)\ge b^*_G-f_G$. Apply Theorem~\ref{round}.
\end{proof}

\section{Lifting selected subspaces}\label{lift}
We work over an algebraic closure and write $R=\W$ for the ring of Witt vectors of length two. Its
ideal $(p)$ has square zero and multiplication by $p$ identifies $R/(p)$ with $(p)$. A lift of a
subspace is a direct summand of a fixed free lift $\wt V$ with the prescribed reduction. Write $\ol
U$ for reduction modulo $p$. For each nonzero proper flat, connected or otherwise, put
\[
                   m_F=\ceil{b_F/p}=q_F+1.
\]
Under \eqref{density}, $1\le m_F\le f_F$. The ceiling specifies how many independent
equations we must lift at $F$. For example, in the projective plane, a point on lines of total
weight at most $p$ needs only one equation. The full incidence at that point can be ignored.

\begin{thm}[Partial lifting]\label{partial}
Assume \eqref{density} and $2\le n\le p+1$. For each nonzero proper flat $F$ choose a direct summand
$U_F\subseteq\wt V$ of rank $r_F\ge m_F$ with $\ol U_F\subseteq F$. Either of the following
hypotheses gives a successful deletion.
\begin{enumerate}[label=\textup{(\alph*)}]
\item On each chain the selected $U_F$ are spanned by subsets of one basis of $\wt V$.
\item On each chain there is a lifted flag $(\wt F)$ of its flats such that $U_F\subseteq\wt F$. If
$n=p+1$, also require a single basis of $V$ on each chain adapted to both the flats and the $\ol
U_F$.
\end{enumerate}
The summands $U_F$ are fixed across chains. The bases and lifted flags may depend on the chain.
\end{thm}

For $n\le p$ we prove the theorem here. Appendix~\ref{endpoint} handles the endpoint, where the
alternating formula below would divide by $p!$.

\begin{cor}[The incidence problem in the plane]\label{planecor}
Suppose $n=3$, $p$ is odd and \eqref{density} holds. View the directions as lines $H_z$
of weights $b_z$ in $\PP(V^*)$. Call an
intersection \emph{heavy} if its incident weight exceeds $p$. It suffices to lift the lines and the
heavy points to $R$ preserving their incidences.
\end{cor}
\begin{proof}
Select each lifted line equation. At a heavy point select its rank-two module of equations. At a
lighter intersection choose a single equation through it distinct from all incident directions and
lift that equation arbitrarily. On a chain the two chosen modules are either nested or have
independent reductions. This gives Theorem~\ref{partial}(a).
\end{proof}

\subsection{From a class to a deletion}\label{classes}
The proof has two steps. First we recover a polynomial satisfying the full order conditions
from a de Rham class. Then we construct such a class by alternating local lifts of Frobenius.
In particular the proof for a union of $p$ bases uses Lemma~\ref{span} directly and is
independent of simultaneous preservation.

Put $Y=\PP(V^*)$, $d=n-1$.
Blow up the proper transforms of the nonempty intersections $\PP(F^\perp)$ of codimension at least
two, in increasing order of dimension. On this maximal wonderful model $\pi:X\to Y$, the full
boundary $D=\sum_F D_F$ includes the strict transforms of the hyperplanes \cite{DP,Li}. It has
simple normal crossings. The divisors through a point form a chain, since the intersection of
incomparable centres is separated first. Write $H$ for the pullback of the hyperplane class. At a
generic point of a centre the earlier blowups have no effect. Consequently
\begin{equation}\label{pull}
 \pi^*H_z=\sum_{F\ni z}D_F,\qquad
 \sum_F b_FD_F\sim NH,\qquad
 \ord_{D_F}^{\log}\pi^*(G\omega)=\nu_F(G)+f_F .
\end{equation}
Here $\omega$ generates $\Omega_Y^d(n)$ and equals $\dd x_1\wedge\cdots\wedge\dd x_d$ on $x_n=1$. In
the last formula the Jacobian contributes $f_F-1$ and expressing $\dd u$ as $u\,\dd\log u$
contributes one.

The indices $F$ below run over all nonzero proper flats. For integers $A_F$ use the complex
\[
 K(A)^j=\Omega_X^j(\log D)\otimes
             \OO_X\Big(pnH-\sum_F A_FD_F\Big).
\]
Exterior differentiation is taken in local Frobenius frames of the twist $pnH$. Its transitions are
$p$th powers, and logarithmic differentiation preserves the boundary ideals. If $p\nmid A_F$,
increasing $A_F$ by one gives a quasi-isomorphic subcomplex. Indeed, with $D_F=(u=0)$, contraction
by $u\partial_u$ anticommutes with the differential up to multiplication by $A_F$ on the quotient.
Only the derivative of $u^{A_F}$ contributes modulo the next power of $u$. Dividing the contraction
by $A_F$ gives a homotopy to zero. In particular
\begin{equation}\label{quasi}
                    K(pm)\longrightarrow K(b)\longrightarrow K(c)
\end{equation}
are quasi-isomorphisms, since the starting orders for the successive inclusions lie between
$c_F=p(m_F-1)+1$ and $pm_F-1$.

\begin{lem}\label{class}
Under the hypotheses on $M$ above, a degree-$d$ hypercohomology class in any complex
of \eqref{quasi} whose restriction to the generic point is nonzero in de Rham cohomology
gives a successful deletion.
\end{lem}
\begin{proof}
The terms of $K(b)$ are $\Omega_X^j(\log D)((pn-N)H)$ by \eqref{pull}. They have no higher
cohomology. For twist zero this is \cite[Theorem A(i)]{Liu}, applied to the image of the
evaluation embedding $V^*\to k^Z$. The image lies in no coordinate hyperplane, since all
directions are nonzero, and the maximal model is precisely the one used here.
For a positive twist $tH$,
intersect with the pullback $S$ of a general hyperplane. It is transverse to $D$ and is the maximal
model for the restricted arrangement. Indeed the hyperplane avoids zero-dimensional intersections
and meets all other centres transversely. Blowup charts then restrict to the blowup charts on the
hyperplane. The logarithmic conormal sequence on $S$ has outer terms
\[
  \Omega_S^{j-1}(\log D|_S)((t-1)H),\qquad
  \Omega_S^j(\log D|_S)(tH).
\]
They are acyclic in positive degrees by induction on dimension. The restriction sequence gives the
assertion by induction on $t$, with negative exterior powers interpreted as zero.

Thus every class in degree $d$ is represented in $K(b)$ by a global top form $G\omega$. Indeed
\eqref{pull} identifies these sections with degree-$T$ polynomials satisfying the full order
inequalities. The positive orders on the hyperplanes remove the logarithmic poles downstairs and
sections extend across codimension two on $Y$.

In the function field on $x_n=1$, the monomials $x^\alpha$ with $0\le\alpha_i<p$ form a basis over
the subfield of $p$th powers. A top form is exact precisely when its component at $(p-1,\ldots,p-1)$
in this basis is zero. Integrate in any variable with smaller exponent to see sufficiency, and
differentiate to see necessity. Since $T-d(p-1)=p-1<p$, only the actual all-$(p-1)$ monomial can
contribute on this chart. Its homogeneous coefficient is $\tau(G)$.

At $N=pn$ Lemma~\ref{span} now writes $G$ as a linear combination of complementary
products, one of which must have nonzero top coefficient. At $N<pn$ add directions in
general position until the length is $pn$, as in the proof of Theorem~\ref{round}. The
full order conditions on $G$ persist because the only new connected proper flats have
rank and count one. Apply Lemma~\ref{span} to the enlarged list, restrict the deletion to
the original labels, and extend it to a basis there.
\end{proof}

\subsubsection*{Direct checks in low dimension}
For the cases of Theorem B in dimensions two and three we need only twist zero.
On $\PP^1$ the two sheaves are $\OO$ and $\OO(|Z|-2)$, and $|Z|\ge2$.
In the plane blow up all distinct intersection points, including double points. We have $H^{>0}(X,\OO_X)=0$. The boundary is connected since each pair of lines is joined
through its exceptional curve. Thus $H^0$ and $H^1$ of $\OO_X(-D)$ vanish, giving the assertion for
top logarithmic forms by Serre duality. For one-forms use
\[
 0\longrightarrow\pi^*\Omega^1_{\PP^2}\longrightarrow\Omega_X^1
       \longrightarrow\bigoplus_E\Omega_E^1\longrightarrow0 ,
\]
with $E$ running over the exceptional curves. In coordinates $(u,v)=(u,ut)$ the quotient is
generated by $\dd t$ modulo $u\,\dd t$. The Euler sequence gives $H^2(X,\Omega_X^1)=0$ and
$H^1(X,\Omega_X^1)$ is spanned by the classes of $H$ and the $E$, since $\OO_X(E)|_E$ has degree
$-1$. These classes are spanned by boundary classes by \eqref{pull}. In the residue sequence for
$\Omega_X^1(\log D)$ the connecting map sends each constant $1$ on a component to its divisor class
up to sign, by logarithmic differentiation of local equations. The components are rational curves,
proving the remaining vanishing.

\subsection{The local maps and their orders}\label{local}
Let $f_Y:Y\to Y'$ denote relative Frobenius, with primes indicating Frobenius twists. Choose an
affine cover $(O_i)$ of $X$ so that the divisors meeting any one open form a chain. This is possible
by deleting the divisors missing each point and refining. On that chain choose a basis adapted to
the selected summands in (a), or to the lifted flag in (b). Coordinatewise $p$th powers give a map
$\wt f_i:\wt Y\to\wt Y'$ lifting $f_Y$, using the Witt Frobenius twist of that basis on the target.
Only projective space needs to be lifted at this step.

Following Deligne and Illusie \cite{DI}, for a local function $g$ on $Y'$ and any lift $\wt g$ set
\begin{equation}\label{AB}
 A_i(\dd g)=\frac{\dd\wt f_i^*\wt g}{p}\bmod p,\qquad
 B_{ij}(\dd g)=\frac{\wt f_j^*\wt g-\wt f_i^*\wt g}{p}\bmod p.
\end{equation}
The numerators vanish modulo $p$. Changing the lift adds zero after division and reduction, by the
vanishing of the differential of a $p$th power and agreement of the reductions. The product rule
gives linear maps on one-forms with functions pulled back by $f_Y$. We have $\dd A_i=0$,
$A_j-A_i=\dd B_{ij}$ and $B_{ij}+B_{jk}=B_{ik}$. Thus $s=(A_i,B_{ij})$, pulled back to the indicated
opens and overlaps, is a degree-one cocycle for the total differential $\delta+(-1)^a\dd$ in \v Cech
degree $a$.

\begin{lem}\label{ordersAB}
Fix $F$ and affine coordinates near the generic point of $\PP(F^\perp)$ whose first $r_F$ numerators
form a basis of $U_F$ upstairs. For each of these coordinates $u'$ the two expressions in \eqref{AB}
have order at least $p$ along $D_F$ in logarithmic frames on every contributing chart or overlap.
\end{lem}
\begin{proof}
Fix a lift of $F$ containing $U_F$, and let $J$ be its ideal on the affine chart. In (a) a selected
numerator pulls back to a sum of $p$th powers of elements of $U_F$ with scalar coefficients. In (b)
the elements can belong to different lifts of $F$ on the different charts. Replacing any such
element by a lift of the same reduction in the fixed lift leaves its $p$th power unchanged over $R$,
since $p^2=0$. The denominator of each pullback reduces to a $p$th power nonzero at the generic point.
Thus the pullbacks lie in $J^p$ in both cases.

The divided differences lie in $\ol J^p$ and the divided differentials in $\ol J^{p-1}\dd\ol J+\ol
J^p\Omega_Y^1$. Division by $p$ preserves these bounds because in coordinates starting with
generators of $J$ they are monomial degree bounds on each component. More explicitly,
the quotient by each bound is flat over $R$, being a localization of a free $R$-module.
In that quotient the elements killed by $p$ are exactly the multiples of $p$, as required
for reduction of the divided expressions. After pullback, both a
generator of $\ol J$ and its differential in a logarithmic frame vanish along $D_F$. This proves the
estimate.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{partial} for $n\le p$]
For $j<p$ and one-forms $\eta_i$ on $Y'$ put
\begin{equation}\label{cup}
 S_j(\eta_1\wedge\cdots\wedge\eta_j)
 =\frac1{j!}\sum_{\sigma\in\mathfrak S_j}\!\operatorname{sgn}(\sigma)\,
 s(\eta_{\sigma(1)})\smile\cdots\smile s(\eta_{\sigma(j)}).
\end{equation}
The cup product shares the last index of the first cochain with the first index of the second and
uses sign $(-1)^{ba'}$ in bidegrees $(a,b),(a',b')$. The product rule makes \eqref{cup} a cocycle.
The pullback of any function on $Y'$ is locally a $p$th power and has zero differential.
Thus \eqref{cup} is alternating and linear over pulled-back functions, so it is independent
of the local coordinates. On the separated variety $X$ the intersections of the affine
opens are affine. The total complex on this cover therefore computes hypercohomology
for the complexes in \eqref{quasi}.

Apply $S_d$ to the generator of $\Omega_{Y'}^d(n)$. The twist becomes $pnH$. At each $D_F$ use the
coordinates of Lemma~\ref{ordersAB}. Every term has at least $r_F$ factors of order $p$ or more, and
all others are regular. These divisorial estimates give a cocycle in $K(pm)$ because the logarithmic
bundles are locally free. At the generic point restrict to one chart. Its component of \v Cech
degree zero is a nonzero multiple of $\prod_{i=1}^d x_i^{p-1}\dd x_1\wedge\cdots\wedge\dd x_d$ in
the affine coordinates of the basis defining $\wt f_i$. Indeed on this chart
$A_i(\dd x'_j)=x_j^{p-1}\dd x_j$, and the $d!$ alternating summands of \v Cech degree zero
are equal after their signs are included. The function-field calculation in
Lemma~\ref{class} proves the claim.
\end{proof}

\section{Heavy points in a line arrangement}\label{plane}
\begin{thm}\label{heavy}
Let distinct lines in the projective plane over an algebraically closed field of odd characteristic
$p$ have positive integral weights at most $p$, of sum at most $3p$. The lines and the points of
incident weight greater than $p$ lift to $\W$ preserving all incidences between them.
\end{thm}

\subsection{What a failure would look like}
Use two affine parameters at each point and two dual parameters at each line. Choose arbitrary
initial lifts and let $e$ be the vector of errors in the incidence equations, divided by $p$ and
reduced. Adding $p$ times a correction $v$ changes $e$ to $e+Jv$, where $J$ is the incidence
Jacobian over $k$. This is Taylor's formula modulo $p^2$. If a lift is impossible there is a row
relation $w^tJ=0$ with $w^te\ne0$.

Retain only incidences in the support of $w$ and their endpoints. Every retained point lies on at
least three retained lines, since the gradients of two distinct incident lines in the point
parameters are independent. The dual assertion holds at each retained line. A lift of just the
retained incidences already contradicts $w^te\ne0$, since we may leave the discarded parameters
unchanged. All weight estimates below still use the \emph{original} arrangement.

Let $S$ consist of the retained points, $m=|S|$, and let $L$ be any line containing the largest
possible number $D$ of them. Write $s=m-D$. We use three observations.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Counting incident weight gives
\begin{equation}\label{weight}
                    m(p+1)\le3pD,\qquad m<3D.
\end{equation}
\item No nonnegative masses on $S$ can have total three and mass at most one on every line. Indeed,
multiplying each point's incident weight by its mass and summing would give a number both greater
than $3p$ and at most $3p$. In particular \emph{every nine points contain four collinear points}, by
giving them mass $1/3$ each.
\item Each point on $L$ requires two other lines, each using at least two points off $L$. The pairs
are disjoint for that point and distinct for different points. Hence
\begin{equation}\label{pairs}
                        2D\le\binom{s}{2}.
\end{equation}
Each line joining a point of $S\cap L$ to three or more points of $S$ off $L$ costs
at least two extra pairs, even if that line was discarded. Indeed, at each point of $S\cap L$
we count at least two lines, charging one pair for each and at least three for each line
containing such a triple. Pairs charged to different lines are distinct.
\end{enumerate}

After three-line covers and $D=3$, only two cases will remain. Either there are five points off $L$,
or there are ten points with four on $L$.

\subsection{Three covering lines}
Two lines cannot cover $S$, since a point on just one would lack two further triples. If the three
lines form a triangle, its vertices are absent for the same reason. In triangle coordinates every
retained line other than a side joins
\[
           (0,1,u),\quad(v,0,1),\quad(1,w,0),\qquad uvw=-1 .
\]
Multiplicative Teichm\"uller lifts preserve all these equations, including the sign since $p$ is odd.

Suppose the covering lines are concurrent. Off the centre each group has at least two points, by the
two triples required at a point of a different group. If all three groups have at least three,
choose three from each to contradict (ii). Thus one group has two points. Each of these projects the
other two groups bijectively onto each other, since every point of either group needs two triples
off its own line. Make the lines parallel by moving their centre to infinity. The projections have
the same nonzero linear part and different constant terms, so their relative permutation is a
nonzero translation. The common group size $a$ is divisible by $p$.

For $a\ge4$ put mass $1/a$ on each of the two larger groups' points, $1/2$ on each of the last two,
and zero at the centre. This contradicts (ii). Otherwise $a=p=3$. Without the centre, \eqref{weight}
fails at $(m,D)=(8,3)$. With it, equality at $(9,4)$ requires every positive-weight line to contain
four points. Only the two larger supporting lines do, and these miss the two points of the third
group.

\subsection{Seven or eight points}
If $D=3$, counting the other points on three triples gives $m\ge7$, and \eqref{weight} gives
$m\le8$. At seven points each pair belongs to exactly one triple. To see why this is impossible,
choose three noncollinear points and a fourth off their three joins. Put them at the coordinate
vertices and $(1,1,1)$. The remaining points are the intersections of opposite joins, hence the
permutations of $(0,1,1)$. Their required collinearity forces $2=0$.

At eight points each point is on three triples, giving eight triples. Each meets six others, so two
triples are disjoint. The other six triples each contain exactly one of the last two points and one
point from each chosen triple. Indeed each must contain at least one of the last two, and there are
only six incidences available there. Either remaining point projects one triple onto the other.

Make the two supporting lines parallel, say $x=0,1$, choosing the line at infinity to miss both
centres. Each projection is $y\mapsto\alpha y+\beta$ with $\alpha\ne0,1$. Their relative permutation
is fixed-point free on three letters, since a common projected pair would force four
points onto a line. Its cube fixes three points and hence is the identity.
By \eqref{weight}, $p\ne3$, so this affine map of order three
is multiplication by a primitive cube root after translating its fixed point to zero. Lift its orbit
using the lifted cube root, which exists since the root is simple. Lift one projection freely and obtain the second by composition. The
centre of a projection is $(1/(1-\alpha),\beta/(1-\alpha))$, so the centres lift as well.

\subsection{Bounding the remaining configurations}\label{boundS}
Assume $D\ge4$ and there is no three-line cover. By \eqref{pairs}, $s\ge5$.
\begin{lem}\label{small}
Either $s=5$, or $(D,s)=(4,6)$.
\end{lem}
\begin{proof}
\casehead{At least five points on $L$}
Suppose $D\ge5$. If $s=6$, four collinear points off $L$ would give a three-line cover. At least
$D-2$ points on $L$ must see a triple among the six, since otherwise three remaining points together
with the six contradict (ii). Thus $15\ge2D+2(D-2)$, impossible.

For $s\ge7$, first suppose seven points off $L$ contain no four collinear. Each six give at least
$D-2$ triple lines meeting $L$ in $S$. Each triple occurs four times, so there are at least
$\ceil{7(D-2)/4}$ such triples. There are at most seven by pair counting, and seven give the
excluded Fano configuration. Six force $D=5$. The three unused pairs have even degree at each vertex
and hence form a triangle. Adding this triangle as a formal block gives a triple system in which
each pair occurs once. Every triple meets all the others by counting at its three points. Thus the
six original triples require distinct intersections with $L$, impossible.

Take a line $K$ with four or more points off $L$. At most three points lie outside $L\cup K$.
Otherwise choose four there, not all collinear, and three on $K$ off $L$ avoiding the intersection
with the unique possible triple line among the four. This gives the forbidden seven. Exactly three
points $C$ remain and they are noncollinear. Write $A,B$ for the two groups on $L,K$ excluding
$O=L\cap K$. We want to keep three points from each group together with $C$. The only
possible four-point lines in such a choice join a pair of $C$ to one point of each of $A,B$.
List all these candidates before making the choice. There are at most three, and if $O\in S$
a third line at $O$ uses a pair of $C$, leaving at most two. Now
$(|A|-3)+(|B|-3)$ is at least three when $O\notin S$ and at least two otherwise. Assign
each candidate line to either $A$ or $B$, assigning at most $|A|-3$ to $A$ and at most
$|B|-3$ to $B$. Omit its point in the assigned group. Taking any three surviving points
from each group gives nine points contradicting (ii).

\casehead{Four points on $L$}
Now $m\le11$. Suppose $m=11$ and call a four-point line full. No two points of $S$ meet every full
line by (ii). If two full lines have disjoint point sets $A,B$, the other three points $C$ are
noncollinear. Every other full line joins a pair in $C$ to a point in each of $A,B$. There must be
three such lines, since two could be met by one point of $A$ and one of $B$. Index their endpoints
$A_i,B_i$ by the omitted $C_i$, $1\le i\le3$. These endpoints are distinct in each group. Denote the
unused points by $A_4,B_4$.

A third line at $A_i$ must use $C_i$ and $B_4$, since the other $B_j$ are already paired with $A_i$
or $C_i$ on a full line. Thus $A_4B_4$ misses $C$. Give each point of $C$ mass $1/3$, the six
indexed endpoints mass $1/6$ each and $A_4,B_4$ mass $1/2$ each. The full lines have mass one. Any
other line contains at most one point of $C$, and the exclusion just proved keeps its mass at most
one. This contradicts (ii).

It remains that the $\ell$ full lines meet pairwise in $S$. Since two points can meet
any four such lines, $\ell\ge5$. At most three full lines pass through any point of $S$, as
each uses three of the other ten points. Thus $4\ell\le33$ and $\ell\le8$. For $\ell=5$ no three
are concurrent, or two points would suffice. Give their ten intersections mass $1/4$ each and the eleventh point mass
$1/2$, again contradicting (ii). For $\ell\ge6$, with $v$ triple intersections,
\[
               4\ell-\binom \ell 2+v\le11,\qquad 3v\ge \ell(\ell-5).
\]
The first counts the union. For the second, each line must meet $\ell-1$ others at four points,
requiring at least $\ell-5$ triple intersections. These bounds exclude $\ell=7,8$.
At $\ell=6$ there are two triple points, each line contains exactly one of them, and they
meet all six lines.
\end{proof}

\subsection{Five points off the line}
Here $D=4$ or $5$ by \eqref{pairs}. Make $L$ the line at infinity. Four collinear affine points are
impossible because every other direction on $L$ requires two disjoint pairs. If a triple occurs, its
direction belongs to $S$, since otherwise its three pairs and $2D$ further pairs exceed ten. The
remaining two points must lie on a parallel line. This leaves just six pairs, so $D=4$ and the other
three directions each match both points on the second parallel to points on the first. In
coordinates $y=0,1$, let the abscissae be $A$ on the first and $b,c$ on the second. The directions
give $A-b=A-c$, hence $p=3$ by translation invariance of $A$. Equality in \eqref{weight} now
requires every positive-weight line to be full, yet only $L$ and the triple line are full and they
miss two points.

There are therefore no affine triples. Every direction in $S$ specifies two parallel disjoint pairs.
Each line except $L$ contains at most three points, so
\[
             (D+5)(p+1)\le Dp+3(3p-p)=(D+6)p .
\]
Here we used that the weight on $L$ is at most $p$, taking it to be zero if $L$ is
absent from the original arrangement. In particular $p\ge D+5>5$. It remains to lift the
parallel pairs.

If two matchings omit the same point, the other four points form a parallelogram. Its unused
diagonals are not parallel in odd characteristic. Each further matching uses one diagonal and an
edge at the omitted point. There are exactly two further matchings. Lift a vertex and two side
vectors, then intersect the two prescribed parallels to the diagonals to recover the fifth point.

Otherwise the omitted points are distinct. With four matchings the two unused pairs form a fifth
matching by counting degrees. This completion is combinatorial. Up to relabelling the five matchings
have the form
\[
             \big\{\{i-1,i+1\},\{i-2,i+2\}\big\},
                    \qquad i\in\Z/5\Z.
\]
Indeed, two matchings have distinct omitted points and form a path on five vertices.
Temporarily name the vertices along this path $0,1,2,3,4$. The matching omitting $2$ uses
$03,14$ or $04,13$. The first choice leaves a triangle, and the second forces the other
two matchings. This proves uniqueness up to relabelling, so we can adopt the cyclic
labelling in the display. A cyclic shift then lets us require the four parallelisms
$i=1,2,3,4$.
Normalize the first three points to $(0,0),(1,0),(0,1)$ and the others to $(a,b),(c,d)$. The four
determinants give
\[
              c=a,\qquad(a-1)d=bc,\qquad d=1,\qquad b=-a.
\]
Thus $a^2+a-1=0$, which gives the fifth parallelism as well. The discriminant $5$ is a unit. Lift
the simple root and use the displayed equations.

\subsection{Ten points, four on a line}
Now $p\ge5$ by \eqref{weight}. Full lines meet pairwise in $S$ or the remaining two points give a
three-line cover. No point meets every full line by (ii). Choose three forming a triangle with
vertices in $S$. Their union contains nine points. A third line through each vertex must use the
remaining point $x$ and a point on the opposite side. Set the triangle at the coordinate vertices
and $x=(1,1,1)$. These three intersections are the permutations of $(0,1,1)$. Write the remaining
side points as
\[
             (0,1,t_1),\quad(t_2,0,1),\quad(1,t_3,0),
                            \qquad t_i\ne0,1 .
\]
A further triple either meets all three sides away from the vertices, or passes through $x$ and two
of the last three points. Its equation is respectively
\begin{equation}\label{orbit}
    \prod_{i\in I}t_i=-1\quad(\varnothing\ne I\subseteq\{1,2,3\}),
        \qquad t_{i+1}=g(t_i),\quad g(t)=1/(1-t),
\end{equation}
with cyclic indices. We lift all equations that hold.

With no equation of the second kind take multiplicative lifts. With at least two, all three hold
because $g^3$ is the identity. The orbit product is $-1$ and no pair has product $-1$. Start at $-1$
if present, giving the orbit $-1,1/2,2$, and otherwise lift any starting value and iterate.

With one equation write $u=g(t)$ and let $v$ be the third entry. Then $tu\ne-1$. The equation
$tuv=-1$ excludes $tv=-1$ and $uv=-1$. If $tv=uv=-1$, we have $t=u$ and $t^2-t+1=0$. Lift the root
(discriminant $-3$) and set $v=-1/t$. No entry here equals $-1$. Otherwise $t=-1$ or $u=-1$
prescribes $t=-1$ or $2$. When $v=-1$, the only possible mixed equation is $tuv=-1$, prescribing
$t=1/2$. These prescriptions are distinct modulo $p$. Lift $t$ as prescribed, or freely, and put
$u=g(t)$. Take $v=-1$ if required, and otherwise use the single mixed equation if present. This
preserves \eqref{orbit}.

All changes of coordinates lift since their determinants are units. Two points with distinct
reductions span a relative line, so the verified collinearities lift every retained incidence. This
contradicts the row relation and proves Theorem~\ref{heavy}.

\begin{proof}[Proof of Theorem B in dimensions at most three]
The union of $p$ bases satisfies \eqref{density}. In dimension three use Theorem~\ref{heavy} and
Corollary~\ref{planecor} for odd $p$. In dimension two every nonzero proper flat is a
line and has $m_F=1$. Lift each line freely and apply Theorem~\ref{partial}(a), since
each nonempty chain has just one member. Dimension one and characteristic two
are immediate. The deleted positions obtained over the algebraic closure have nonzero determinant
and nonzero complementary coefficient over $k$.
\end{proof}

\section{A bounded family of subspaces in fixed dimension}\label{compression}
The same finite approximation proves Theorems C and D. We first show that a bounded number of
directions can be treated uniformly. We then preserve only the counts on subspaces that cannot lose
a small fraction of the list without dropping rank.

\begin{lem}\label{finite}
For fixed $n,L$ and all sufficiently large primes $p$, any union of $p$ bases supported on at most
$L$ directions admits a successful deletion.
\end{lem}
\begin{proof}
For $n=1$ delete one label. Suppose $n\ge2$.
For each of the finitely many patterns of zero and nonzero minors of an $n$-row matrix with at most
$L$ columns, take the corresponding locally closed scheme of finite type over $\Z$. Outside finitely
many primes every geometric point belongs to a locally closed subscheme smooth over the base.
Indeed, stratify the reduced generic fibre into smooth locally closed pieces, by successively taking
a dense smooth open in the reduced remainder. Spread the pieces out over a localization of $\Z$ and
take their relative smooth loci. The uncovered constructible set has empty generic fibre, so its
image on the base is finite by Chevalley's theorem \cite{Stacks}. This includes the case of an empty
generic fibre.

Smoothness lifts the point over the square-zero extension $\W\to k$ after extending to an algebraic
closure. Every zero minor remains zero and every nonzero minor is a unit. Pivoting on a maximal unit
minor shows that each sublist spans a direct summand of the required rank. These summands form
lifted flags. Apply Theorem~\ref{partial} with $U_F$ the entire lifted flat and $p\ge n$. The
conclusion descends.
\end{proof}

\begin{lem}[Preserving finitely many counts]\label{compress}
Fix $n,H_0$. For $p$ sufficiently large let $M$ be a union of $p$ bases and let $\cS$ consist of at
most $H_0$ subspaces. There is a product $P$ of degree $T$ over an extension with
\[
                 \tau(P)\ne0,\qquad \nu_G(P)+f_G\ge b_G
                                   \quad(G\in\cS).
\]
\end{lem}
\begin{proof}
Record the members of $\cS$ containing each occurrence. For each record take $n$ variable vectors in
the intersection of its members, with empty intersection interpreted as $V$. Within each basis
assign positions with the same record to distinct variables, reusing the same pool for every basis.
Each determinant is a nonzero polynomial because for that basis one can specialize to the original
vectors. Over an infinite extension make all determinants nonzero simultaneously. The new bases have
at most $n2^{H_0}$ directions and no marked count has decreased. Apply Lemma~\ref{finite} and take
the product after its successful deletion.
\end{proof}

\begin{lem}\label{marks}
Let $1\le N\le pn$ and $0<\eta<1$. Call a nonzero proper flat $G$ marked if $b_G-b_U\ge\eta p$ for
every proper subspace $U<G$. Then
\[
 \#\{\text{marks}\}\le H_0:=\sum_{t=1}^{n-1}(n/\eta)^t .
\]
Every proper flat $E$ contains a mark or $0$, denoted by $D$, with $b_D>b_E-n\eta p$.
\end{lem}
\begin{proof}
For a marked $t$-flat, $t$ independent draws with replacement from $M$ form a basis of it with
probability at least $(\eta/n)^t$. At each draw use the occurrences in the flat outside the
preceding span. Distinct $t$-flats give disjoint events. For the second claim descend to a proper
subflat whenever this costs less than $\eta p$ occurrences. Any subspace has the count of the span
of its labels. There are at most $n-1$ steps.
\end{proof}

\begin{proof}[Proof of Theorem C]
It suffices to treat $m$ bases with $m\le(1-\eps)p$. Indeed, for a general list we may take
$m=\ceil{(1-\eps)p}$ and use $\eps/2$ in the assertion for bases once $p\ge2/\eps$. Apply Edmonds'
theorem, complete the independent lists to bases, then restrict and extend the deletion as in
Theorem~\ref{round}.

Let $\cS$ consist of the marks of the $m$ bases for $\eta=\eps/(4n)$.
For each basis $B$ record the vector $(|B\cap
G|)_{G\in\cS}$ of its counts on the marks. There are at most $K=(n+1)^{\ceil{H_0}}$ records. If a
record has frequency $\theta$ among the $m$ bases, repeat a representative either $\floor{p\theta}$
or $\ceil{p\theta}$ times, rounding so the total is $p$. The new counts satisfy
\begin{equation}\label{frequency}
             \left|b^*_G/p-b_G/m\right|\le nK/p
                              \qquad(G\in\cS).
\end{equation}
For $F\in\CC$ with $b_F>p$ let $j=q_F\ge1$. Lemma~\ref{marks} gives a nonzero mark $D\subseteq F$
with $b_D>jp-\eps p/4$. Hence
\[
          \frac{b_D}{m}>\frac{j-\eps/4}{1-\eps}\ge j+3\eps/4 .
\]
For large $p$, \eqref{frequency} gives $b^*_D\ge jp+1$. Apply Lemma~\ref{compress} to the new bases
and the same marks. Its product satisfies \eqref{rounded} on every original flat in $\CC$, so
Theorem~\ref{round} gives the deletion.
\end{proof}

\subsection{A projection that raises the order}
\begin{lem}\label{raise}
Let $P$ be a product of degree $T$ with $\tau(P)\ne0$. Suppose $\rho:V\to D$ is the identity on $D$
and preserves every member of $\cS$. If
\[
               (j-1)p<\nu_D(P)+f_D<jp,
\]
one may replace $P$ by another such product with $\nu_D(P)+f_D=jp$ without decreasing any order on $\cS$.
\end{lem}
\begin{proof}
In a basis of $D$ and $\ker\rho$, the substitution $1+t\rho$ acts on the top degree by
$(1+t)^{(p-1)f_D}$. Comparing linear terms and separating the $a=\nu_D(P)$ factors already in $D$
gives
\[
            \sum_{\substack{v\text{ factor of }P\\v\notin D}}
                  \tau\big((P/v)\rho(v)\big)
                         =\big((p-1)f_D-a\big)\tau(P)\ne0 .
\]
Replace one factor giving a nonzero summand. This raises $a$ by one and loses no factor from any
prescribed subspace. Repeat up to $jp$.
\end{proof}

\begin{proof}[Proof of Theorem D, with a projection obstruction]
Use Lemma~\ref{marks} with $\eta=\eps/(n+1)$ and retain as $\cS$ just the marks of count greater
than $(1-\eps)p$. Take $P$ from Lemma~\ref{compress}. For each $F\in\CC$ with $b_F>p$, put $j=q_F$
and choose $E\subseteq F$ minimal with $b_E>jp$. Descend from $E$ to a mark $D$ as in
Lemma~\ref{marks}. Then $b_D>b_E-n\eta p>jp-\eps p$, so $D\in\cS$.

If $b_D+f_E-f_D\ge jp+1$, the order on $D$ already gives \eqref{rounded} on $F$. Otherwise
\[
 D\subsetneq E,\qquad
 jp-\eps p<b_D\le jp-(f_E-f_D)<jp<b_E<jp+\eps p.
\]
The upper bound on $b_E$ follows from $b_E-b_D<n\eta p$.
Also $jp<b_E\le pf_E$ gives $1\le j\le n-2$. If a projection onto $D$ preserves
every member of $\cS$, we can achieve $\nu_D(P)+f_D\ge jp$. Indeed the current
order plus dimension is at least $b_D>(j-1)p$, so Lemma~\ref{raise} applies whenever
an increase is needed. The strict inclusion supplies the additional unit on $E$. Every
bound obtained in this process follows from an order on a mark, so all earlier bounds persist.

Were all these projections available, Theorem~\ref{round} would give a successful deletion. Thus for
some displayed pair there is no projection onto $D$ preserving $\cS$, even after scalar extension.
For fixed $D,\cS$ this is a linear consistency test on the entries of $\rho$.
\end{proof}

\section{Practical criteria in arbitrary dimension}\label{tests}
Theorem~\ref{round} admits simple witnesses that avoid lifting. Throughout this section assume
\eqref{density} unless a different list is specified. Put $\cA=\{F\in\CC:b_F>p\}$.

\begin{prop}[A basis as witness]\label{witness}
A basis $U$ over any extension suffices for a successful deletion if
\[
            f_F+(p-1)|U\cap F|\ge c_F\qquad(F\in\cA).
\]
In particular it suffices to have $|U\cap F|\ge q_F$ for every $F\in\cA$.
\end{prop}
\begin{proof}
Use $P_U^{p-1}$ in Theorem~\ref{round}. Its top coefficient is nonzero, and $q_F\le f_F-1$ by
\eqref{density}.
\end{proof}

\begin{cor}\label{easy}
A successful deletion exists in each of the following situations.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The sets $Z\cap F$ for $F\in\cA$ are laminar, meaning that each pair is nested or disjoint.
\item The subspaces of $\cA$ form the union of two chains.
\item $n\ge4$ and every member of $\cA$ has dimension at most two.
\end{enumerate}
\end{cor}
\begin{proof}
In (i) give $F$ a demand of $q_F-\sum_C q_C$ where $C$ ranges over the maximal strict subflats of
$F$ in $\cA$. The demand is nonnegative by disjointness and $\sum_C(b_C-1)\le b_F-1$. Take this many
copies of $Z\cap F$. For any subcollection with distinct maximal flats $F_i$, its size is at most
\[
                  \sum_i q_{F_i}\le\sum_i b_{F_i}/p
                    \le b_{\sum_i F_i}/p\le\dim\sum_i F_i .
\]
The independent transversal theorem \cite{Rado} supplies independent representatives. Extending them
to a basis meets all demands since the total below and including $F$ is $q_F$.

In (ii) two flags have a common adapted basis. For flags $(A_i),(B_j)$ including $0,V$, choose a
complement in $A_i\cap B_j$ of $(A_{i-1}\cap B_j)+(A_i\cap B_{j-1})$. These complements span by
induction and their dimensions sum to $n$ by telescoping. For (iii) two distinct such planes sharing
a label would span a proper connected three-space in $\cA$, since the shared label puts both planes
in the same connected component. Thus (i) applies.
\end{proof}

\begin{prop}[Cyclic order]\label{cyclic}
Suppose $E$ is a union of $r$ bases with a cyclic order of the occurrences in which each connected
proper flat occupies an interval. If $r=p$, there is a successful deletion. If $2r<p$, the entire
product $P_E$ survives.
\end{prop}
\begin{proof}
Colour the positions periodically with $r$ colours. For any colour $U$ and any connected proper flat
with $w_F$ occurrences,
\[
             \floor{w_F/r}\le |U\cap F|\le\ceil{w_F/r}\le f_F .
\]
The upper bound extends by components to every flat. Thus each colour is a basis. In the first case
use $b_F=w_F$. In the second give each direction weight one more than its multiplicity, so
$b_F\le2w_F$. Both choices give $q_F\le\floor{w_F/r}$. Apply Proposition~\ref{witness}. In the
second case the deletion removes at most one copy of each direction, so $P_E$ divides the surviving
product.
\end{proof}

\begin{ex}
In dimension four order the occurrences as
\[
  x_1,\ x_1,\ x_1+x_2,\ x_2,\ x_2+x_3,\ x_3,\ x_3+x_4,\ x_4 .
\]
They split into the coordinate basis and $x_1,x_1+x_2,x_2+x_3,x_3+x_4$. At five, giving each
direction its multiplicity plus one makes the consecutive coordinate planes have counts $7,6,6$.
They are incomparable and adjacent planes share a label, so neither of the first two tests of
Corollary~\ref{easy} applies. The interval test does apply. After alternating coordinate signs the
directions represent the edges of a four-vertex path with all four edges to an extra vertex. Each
circuit of distinct directions consists of a subpath and its two end edges to the extra vertex.
Circuits linked by shared edges give an interval of vertices, and closure includes all edges on that
interval to the extra vertex. This accounts for every connected flat of rank at least two.
\end{ex}

\subsection{Products and flags}
More generally, to prove that $P=\prod_{z\in Z}z^{a_z}$ survives, one may use the weights
$b_z=a_z+1$ on its distinct directions and prove successful deletion. In particular this works under
\eqref{density} in dimension at most three, or at most five in characteristic three.
Work in the span of the directions, partition into $p$ independent lists, complete them
to bases and invoke Theorem A or B. Each direction has at least $a_z$ occurrences left.

For a flag $0=V_0<\cdots<V_\ell=V$, group occurrences by the first $V_i$ containing them and project
each group to $V_i/V_{i-1}$. If the projected products survive, so does their product upstairs.
Indeed the component of least degree in $V_{\ell-1}$ is obtained by using only the projections from the
last group. Repeating gives the tensor product of the projected products, and monomial truncation
respects this multigrading. This argument counts coincident directions \emph{after} projection. In a
union of $p$ bases, equality $b_{V_i}=p\dim V_i$ makes each projected group a union of $p$ bases.
Successful deletions in all quotients then combine to a basis by triangularity.

\begin{cor}\label{flag}
Let $E$ be a union of $r\ge2$ bases, $p\ge2r+1$. Suppose $|E\cap V_i|=r\dim V_i$ on a flag with
increments at most three. Then $P_E\prod_{i=1}^s h_i\ne0$ in $B(V)$ for any $s\le p-2r$ nonzero
linear forms $h_i$.
\end{cor}
\begin{proof}
In each quotient the original vectors form $r$ bases. Place each additional factor in its first flag
space. With one extra copy per distinct projected direction the count on a line is at most $r+s+1\le
p$. In dimension $t\ge2$ it is at most $2rt+2s\le pt$. Use the preceding argument.
\end{proof}

\begin{ex}[Two bases at five]
Colour the two bases red and blue. Give each distinct direction its multiplicity plus one and test
the red basis in Proposition~\ref{witness}. A connected proper flat failing the test, with $s$ red
and $t$ blue occurrences, has
\[
       2(s+t)\ge b_F\ge5(s+1)+1,\qquad t\ge\ceil{3s/2+3}.
\]
Indeed $q_F\ge s+1$ is necessary. Also $s\ge1$ since a connected flat of blue labels alone is a
line. Thus $f_F\ge5$ and $f_F-s\ge4$. If the product vanishes this imbalance must occur for both
colours in every repartition into two bases.
\end{ex}

\section{The remaining problem}
The first dimension left open here in characteristic three is six. In a least
counterexample of that dimension, Theorems~\ref{least} and~\ref{tracecriterion}
force a four-space containing ten labels or a hyperplane containing at least
eleven. Indeed ranks one through three meet the exchange bounds, while the
rank-four count is at most ten by the deficit bound. Corollary~\ref{fewdirections} also requires
at least twelve directions.

Theorem~\ref{round} reduces the unrestricted conjecture to finding one polynomial of nonzero top
coefficient satisfying \eqref{rounded}. In fixed dimension Theorem D singles out a narrow range of
counts, but the smaller flat $D$ can have dimension greater than $j$. Then $p\dim D-b_D$ can be
large, beyond the small deficits treated in Theorem~\ref{least}. The examples in Appendix~\ref{limits} show why
a proof requiring all the selected subspaces of Theorem~\ref{partial} cannot settle the general
case.

\appendix

\section{An algebraic proof of simultaneous preservation}\label{exchange}
We prove Theorem~\ref{preservation}. The proof adapts the exchange argument of Wu and Yang
\cite[Sections 3--4]{WY} to positive characteristic. The logarithmic approach to the
characteristic-zero problem also appears in Davis \cite{Davis}. The argument below is
self-contained. We first exchange one factor and record the possible denominators. Next we
prove uniqueness over the parameter field. This lets us choose a separate sequence of exchanges
for each flat, thereby excluding every pole through the origin. Specialization then preserves
the required coefficients by exactness of a differential form.

\subsection{A generic affine chart}
In rank one both spaces are the entire homogeneous component. Otherwise extend scalars
to an infinite field and choose a linear form $q$ outside
every proper span of labels. Use the affine chart $q=1$, of dimension $d=n-1$. We use the same
letter for a homogeneous form and its restriction to this chart. Put
\[
 \Omega=\iota_{\rm Eu}(\dd x_1\wedge\cdots\wedge\dd x_n),
 \qquad e_z=\dd z/z,\qquad
 \cL=\Span_k\{\Omega/P_I:I\subseteq Z\text{ a basis}\},
\]
where $\iota_{\rm Eu}$ is contraction by the Euler field before restriction. For a list $J$ let
$e_J$ be its ordered wedge and $v_b(J)=\bigwedge_{z\in J}(e_z-e_b)$. The wedge $e_J$ is nonzero
precisely when $q,J$ are independent. Similarly $v_b(J)\ne0$ precisely when $b,J$ are independent.
For $|J|=d$, the determinant identity gives
\[
             e_J=\det(q,J)\frac{\Omega}{P_J},\qquad
             v_b(J)=\det(b,J)\frac{\Omega}{bP_J}.
\]
These follow by contracting the corresponding homogeneous wedges before restriction. For any fixed
$b\in Z$ the $v_b(J)$ span $\cL$. Indeed, for a basis $I$ not containing $b$, expand $b$ in $I$ in
the numerator of $b/(bP_I)$.

With independent parameters $\lambda_z$ put
\[
             w_\lambda=\sum_z\lambda_z e_z,\qquad
             D_\lambda=\dd+w_\lambda\wedge{},\qquad
             \lambda_F=\sum_{z\in Z\cap F}\lambda_z .
\]
The parameters are constant under $\dd$. Thus $D_\lambda^2=0$ and for a label monomial $U$ with
integral exponent vector $u$, allowing negative powers,
\begin{equation}\label{shift}
                       D_\lambda(U\xi)=U D_{\lambda+u}\xi .
\end{equation}
Let $K$ be the function field of the chart. For a space $A$ of rational forms write
$A[\lambda]=A\otimes_k k[\lambda]$ and $A(\lambda)=A\otimes_k k(\lambda)$.
In particular, exactness over parameter fractions means exactness in
$\Omega^\bullet_{K/k}(\lambda)$, where every parameter denominator can be cleared by a
polynomial in $k[\lambda]$.

\begin{lem}[One exchange]\label{oneexchange}
Given $h,b\in Z$, an integral translate $\mu$ of $\lambda$, and $\eta\in\cL(\lambda)$, there are
$\eta'\in\cL(\lambda)$ and a rational $(d-1)$-form $\xi$ with
\[
                          \eta-(h/b)\eta'=D_\mu\xi .
\]
After clearing the input denominator, the only possible denominator factors of $\eta'$ are $\mu_F$
with $F\in\CC$, $h\in F$ and $b\notin F$.
\end{lem}
\begin{proof}
Write $\nu=\mu-\one_b$, with $\one_b$ the unit vector at $b$, and $w_G=\sum_{z\in G\cap Z}\nu_z
e_z$. For any proper flat $G$ containing $h$ with basis $L$, we claim
\begin{equation}\label{rec}
          e_L=w_G\wedge\sum_J a_J e_J,\qquad
          (h,J)\text{ a basis of }G,
\end{equation}
using only denominators $\nu_S$ for connected $S\subseteq G$ containing $h$. Induct on rank. If $G$
is disconnected, split $L$ along its components and apply the claim to the component containing $h$.
Wedging back the other components permits adding their terms to $w_G$, since each term wedges to
zero with its own full component. Each component is a flat of the full list.

For connected $G$, expand $v_z(L)=0$ for $z\in G\cap Z$ and sum with weights $\nu_z$. This gives,
for $L=(z_1,\ldots,z_t)$,
\[
            \nu_G e_L=\sum_i(-1)^{i-1}w_G\wedge e_{L\del z_i}.
\]
If $h$ completes the shortened list, this gives the required term of \eqref{rec}. Otherwise let $S$
be its span and use induction on $S$. In $w_G\wedge w_S$ replace $w_S$ by $w_S-w_G$. Each resulting
term adjoins a label outside $S$, hence gives the required basis with $h$. Division by $\nu_G$
proves \eqref{rec}, including rank one.

By the spanning assertion it suffices to treat $\eta=v_b(I)\ne0$, with $b,I$ a basis.
Then $b\eta$ is a scalar multiple of $e_I$. If $h$ completes
$I$, this is in $h\cL$. Otherwise apply \eqref{rec} to $G=\Span I$. Replacing $w_G$ by $w_\nu$
incurs only terms $e_z\wedge e_J$ with $z\notin G$, which lie in $h\cL$ by the determinant formula.
Thus $b\eta-h\eta'=w_\nu\wedge\rho$ with $\dd\rho=0$, since $\rho$ is a
$k(\lambda)$-linear combination of logarithmic wedges. By \eqref{shift} we can take
$\xi=\rho/b$. All denominator flats avoid $b$, so $\nu_F=\mu_F$ for them.
\end{proof}

\subsection{Why the order of exchanges is immaterial}
We include a short version of the substitution argument of \cite[Lemmas 3.3--3.4]{WY}. At the
generic point let $\pi_0$ denote restriction in parameter space to $w_\lambda=0$. The coefficients
of $w_\lambda$ in a differential basis are $d$ independent linear forms in $\lambda$ over the
function field. We may solve for the parameters of any $d$ independent labels $I$. Indeed $q,I$ form
a basis, and writing $z=c_{z0}q+\sum_{b\in I}c_{zb}b$ gives
\begin{equation}\label{substitution}
                   \lambda_b=-b\sum_{z\notin I}c_{zb}\lambda_z/z\qquad(b\in I).
\end{equation}
The solutions describe the same linear subspace for every $I$. In particular the
coordinate ring of this subspace is a polynomial ring over $K$ in the remaining parameters.
\begin{lem}\label{sub}
The restriction $\pi_0$ is injective on $\cL[\lambda]$.
\end{lem}
\begin{proof}
Allow parallel labels with separate parameters for the induction. Write the form as
$H\Omega/P_Z$, where $H$ is a parameter
polynomial with coefficients in the span of products complementary to bases of the labelled list
$Z$. We prove that $\pi_0 H=0$ implies $H=0$ by induction on the list size. In rank one the
restriction does nothing.

Fix a label $h$. We may solve \eqref{substitution} avoiding $h$, since removing one label loses at
most one rank. Thus $\lambda_h$ is free. Cancel its highest common power in $H$, assuming $H\ne0$,
so $H_0=H|_{\lambda_h=0}\ne0$. We claim $h\mid H_0$. This is immediate for a parallel label since
every complementary product then contains such a factor. Otherwise solve with $h\in I$ and restrict
to $h=0$. No denominator on the right vanishes identically. The substituted $\lambda_h$ becomes
zero, and the other equations are exactly \eqref{substitution} for the contracted list with the
induced generic $q$. Indeed, the inverse image of any proper span in the contraction
is a proper span containing $h$. Only products complementary to bases containing $h$ can
remain. By induction $H_0$ vanishes on $h=0$ in the chart. Since $H_0$ is homogeneous in
the original variables, this proves the asserted divisibility.

Write $H_0=hG$. The full order inequalities for $H_0$ imply those for $G$ on deletion of $h$. This
deletion spans, for otherwise the order along its span would be at least
$(|Z|-1)-(n-1)>\deg G$. By Lemma~\ref{span},
$G$ is in the new complementary span coefficientwise. Solve avoiding $h$ and put $\lambda_h=0$.
Cancelling $h$ gives the restricted vanishing for the deletion, contrary to induction.
\end{proof}

\begin{lem}\label{primitive}
If a nonzero rational top form $\psi$ polynomial in $\lambda$ is $D_\lambda$-exact over parameter
fractions, it has a primitive polynomial in $\lambda$ of strictly smaller parameter degree.
Consequently $g\theta$ with $0\ne g$ independent of $\lambda$ and $\theta\in\cL(\lambda)$ is exact
only when $\theta=0$.
\end{lem}
\begin{proof}
Over the function field, wedge multiplication by $w_\lambda$ is the Koszul differential on $d$
independent parameter coordinates. It is exact below degree $d$, and its top image consists
precisely of top forms vanishing under $\pi_0$. Both facts follow by tensoring the one-variable
complexes of multiplication by a coordinate.

Choose $0\ne C\in k[\lambda]$ clearing a primitive's denominators and a polynomial $\zeta$ of least
degree with $D_\lambda\zeta=C\psi$. Denote highest homogeneous parts by subscripts. If
$w_\lambda\wedge\zeta_l=0$, Koszul exactness gives $\zeta_l=w_\lambda\wedge\beta_{l-1}$, so
subtracting $D_\lambda\beta_{l-1}$ lowers the degree, a contradiction. Thus
\[
                      C_j\psi_m=w_\lambda\wedge\zeta_l\ne0 .
\]
By Lemma~\ref{sub}, $\pi_0 C_j\ne0$ (multiply by any nonzero element of $\cL$). Hence
$\pi_0\psi_m=0$. The top image description gives $\psi_m=w_\lambda\wedge\gamma_{m-1}$. Subtract
$D_\lambda\gamma_{m-1}$ and continue by decreasing degree. A nonzero remainder of parameter degree
zero is impossible, since the top image of the Koszul differential has positive parameter degree.
This proves the first assertion. For the second clear the denominators of $\theta$ and compare top
degrees again. Its leading part would vanish under $\pi_0$, contradicting Lemma~\ref{sub}.
\end{proof}

\subsection{The shift and specialization}
\begin{proof}[Proof of Theorem~\ref{preservation}]
Write $G=P_M$. For a label monomial $T_0$ of degree $N-n$, choose an auxiliary basis $I\subseteq Z$
and set $U=T_0P_I$ with exponent vector $u$. Start from $\Omega/P_I$ at parameter $\lambda+u$.
Factor $G/U$ into ratios $h/b$ of labels, possible since the degrees agree. Apply
Lemma~\ref{oneexchange} successively, shifting the parameter by $\one_h-\one_b$ at each step.
Multiplication by $U$ times the preceding ratios and summation using \eqref{shift} give
\[
                   T_0\Omega-G\theta_{T_0}=D_\lambda\Xi_{T_0},
                           \qquad \theta_{T_0}\in\cL(\lambda).
\]
The labels span. By linearity this gives a representative $\theta_H$ for every homogeneous $H$ of
degree $N-n$. Lemma~\ref{primitive} makes it independent of the monomial expansion, the basis $I$
and the exchanges.

Take $H\in\cR_b$ and fix $F\in\CC$. Expand in a basis of labels adapted to $F$ and use that basis
also for $I$. A term with $a$ factors in $F$ has $a\ge\nu_F(H)$. The parameter sum starts at
$\lambda_F+a+f_F$ and ends at $\lambda_F+b_F$. Pair numerator and denominator factors within $F$ and
within its complement as far as possible. Remaining crossings go in only one direction. By
Lemma~\ref{oneexchange} only inward crossings can introduce denominators for $F$, and then only
$\lambda_F+j$ with $a+f_F\le j<b_F$. Since $a+f_F\ge c_F$, no such $j$ is divisible by $p$. A
different flat has a different parameter support. Repeating the argument separately for every $F$
excludes all factors through the origin from the reduced denominator of $\theta_H$.

Choose a denominator $C\in k[\lambda]$ of $\theta_H$ with $C(0)\ne0$. Although the
original primitive may have poles at zero, the exact form
$C(H\Omega-G\theta_H)$ is polynomial in the parameters. By Lemma~\ref{primitive} it has a
polynomial primitive. At zero $D_0=\dd$, so after division by $C(0)$ we obtain
\[
           \Pi(H)\Omega=G\theta_H(0),\qquad
                   (H-\Pi(H))\Omega=\dd\zeta
                           \quad\text{on }q=1.
\]
The first identity gives a homogeneous polynomial in $\cM_b$. Uniqueness fixes every element of
$\cM_b$ since its representative can be taken constant.

Pass to any chart $x_n=1$ by the rational map $x\mapsto x/q(x)$. Its pullback
multiplies $\Omega$ by $q^{-n}$, since any extra radial argument in the alternating volume
form vanishes. The polynomial factor contributes $q^{-(N-n)}$. As $p\mid N$ we have
$\dd(q^N)=0$, so multiplication by $q^N$ preserves exactness. Up to a nonzero constant,
the resulting exact form is
\[
     (H-\Pi(H))(x_1,\ldots,x_d,1)\,\dd x_1\wedge\cdots\wedge\dd x_d .
\]
Its coefficient is a sum of partial derivatives of rational functions. Over
$k(x_1^p,\ldots,x_d^p)$, the monomials $x^a$ with $0\le a_i<p$ form a basis of
$k(x_1,\ldots,x_d)$. This follows by grouping polynomial monomials by their residues and
clearing denominators by $p$th powers. Each partial derivative kills the coefficient field,
so its image has zero component at $(x_1\cdots x_d)^{p-1}$. For a polynomial this means
that every coefficient with all $d$ exponents congruent to $-1$ vanishes. Homogeneity
determines the last exponent.

The same retraction thus works in every basis. To descend to $k$, impose the retraction
and coefficient identities in all $k$-bases as a linear system over $k$. Only finitely
many independent equations occur, and solvability over an extension implies solvability
over $k$.
\end{proof}

\subsection{A nonremovable pole at five}\label{pole}
Over $\F_5$ put $X=\sum_{i=1}^4x_i$, $Y=\sum_{i=1}^4 i x_i$ and take the six distinct rows $Y$ and
$X+aY$ for $a\in\F_5$. Each meets at least three variables, and any two together meet four. With
capacity three on each variable, every $k$ rows meet total capacity at least $2k$. Yet
\[
                  P=Y\prod_{a\in\F_5}(X+aY)=X^5Y-XY^5
\]
has no term within these capacities. This is why the support theorem of \cite{WY} needs its
characteristic hypothesis.

Give these six directions and the four coordinates weight two. For $H=(x_1x_2x_3x_4)^4$ the only
connected proper flat failing \eqref{rounded} is $F=\langle X,Y\rangle$. Indeed two rows already
span $F$ and two coordinates together with $F$ span the whole space. One additional coordinate is a
coloop. A flat $L$ containing $t\ge1$ coordinates and at most one row has
$b_L\le2t+2\le5t\le\nu_L(H)+f_L$. A lone row needs only order zero. On $F$ the count is $12$, so
$c_F=11$ while $\nu_F(H)+2=2$.

The denominator argument excludes all possible poles at the origin except $\lambda_F$. If that
factor also cancelled, specialization would produce a complementary combination of trace one. Each
complementary product is divisible by $P$ and has trace zero. Thus a pole along $\lambda_F=0$ is
unavoidable.

\section{The endpoint and the obstruction to lifting}\label{endpoint}
We give the endpoint proof of Theorem~\ref{partial} and record how to test its hypotheses. The idea
is to apply \eqref{cup} in degrees below $p$ on a dual complex. Duality then supplies precisely the
degrees needed at the top.

\subsection{One order condition on the dual complex}
Use the maximal model of Section~\ref{classes}, the relative Frobenius maps $f_X,f_Y$ and their
twists. Work on $X'$ with the complex of vector bundles $E^\bullet=\pi'^* f_{Y*}\Omega_Y^\bullet$.
Its differential is $\OO_{X'}$-linear. Near the generic point of $D'_F$ choose affine coordinates
$x_i$ on $Y$ with a common denominator nonzero at the generic point of the centre. The first $r=r_F$
numerators span $\ol U_F$. A basis of $E^j$ consists of
\[
      e_{\alpha,J}=x^\alpha\dd x_J,\quad 0\le\alpha_i<p,\quad |J|=j,
      \qquad h=h_F(\alpha,J)=\sum_{i=1}^{r}(\alpha_i+\one_{i\in J}).
\]
For a coefficient $a$ at $e_{\alpha,J}$ impose the single condition
\begin{equation}\label{duallattice}
                    v_F(a)\ge-\ceil{h/p},
\end{equation}
where $v_F$ is valuation at $D'_F$. Define $\cB^\bullet$ by these conditions in codimension one and
by the usual regularity of $E^\bullet$ elsewhere, taking the intersection in the rational bundle.
The differential preserves the multidegree $\alpha+\one_J$ of each nonzero term.

For independence of coordinates, a transition coefficient $a$ from weight $h$ to weight $h'$ satisfies
\begin{equation}\label{transition}
                         p v_F(a)+h'\ge h .
\end{equation}
Indeed each old selected coordinate is a linear combination of new selected variables divided by a
common affine linear unit at the centre. Count one for each selected variable or differential. The
quotient rule preserves the lower bound $h$ on numerator weight. Bring the denominator to a $p$th
power and extract $p$th powers in the numerator to obtain the new basis. Each extracted selected
power contributes at least one to the coefficient valuation downstairs on $X'$, and the other powers
contribute nonnegative valuation. This proves \eqref{transition}. Taking ceilings gives
\eqref{duallattice} in the new coordinates, and the reverse change gives equality of the two
modules.

At a point use a basis simultaneously adapted to the selected reductions of the chain there, taking
the appropriate subsets of indices in $h_F$. A denominator can be chosen from the basis elements
nonzero at the image point, since every selected element vanishes there. The conditions are now
diagonal. For each multidegree they give one coefficient line bundle, the product of the
corresponding powers of the local divisor equations. Thus the complex is locally free. A multidegree
with an entry strictly between $0$ and $p$ is contractible by the two-term differential in that
variable with invertible coefficient. The remaining summands have zero differential with
representatives $x^{(p-1)\one_J}\dd x_J$. Ordinary Cartier identifies them rationally with $\dd
x'_J$. In $\cH^j(\cB^\bullet)$ the permitted pole order of this representative is the number of
selected indices in $J$. In particular all cohomology sheaves are locally free.

Put $M_0=\pi'^*\Omega_{Y'}^d$. Under wedge product and the ordinary top Cartier trace, the dual
complex $\cC^\bullet=\mathcal{H}om(\cB^\bullet,M_0[-d])$ is the subcomplex of the rational
$E^\bullet$ given by
\begin{equation}\label{primal}
                         v_F(a)\ge r-\floor{h/p}.
\end{equation}
Indeed $e_{\alpha,J}$ pairs up to sign only with the complementary exponent $(p-1)\one-\alpha$ and
differential set $J^c$. Their weights are $h$ and $pr-h$. The bounds sum to zero since
$r-\floor{h/p}=\ceil{(pr-h)/p}$. The trace kills exact forms, giving a perfect pairing of complexes.
The local splitting gives $\cH^d(\cC^\bullet)=M_0$.

\subsection{Splitting and return to the arrangement}
We claim that \eqref{cup} gives morphisms
\begin{equation}\label{split}
                  \cH^j(\cB^\bullet)[-j]\longrightarrow\cB^\bullet
                        \qquad(0\le j<p)
\end{equation}
in the derived category, inducing the identity on degree $j$ cohomology. Use the sheaf \v Cech
resolution on the chosen opens of $X'$ and the usual inclusion for $j=0$. Apply the formula to
rational forms on $Y'$ and extend $\OO_{X'}$-linearly. We verify the allowed orders.

In case (a) an input $\dd x'_J$ with $l$ selected indices gives weight at least $pl$ before
extraction of $p$th powers, by the ideal calculation in Lemma~\ref{ordersAB} with the selected ideal
$I$ in place of $J$ there. Thus every coefficient at weight $h$ satisfies $pv_F(a)+h\ge pl$ by the
calculation of \eqref{transition}.

For (b), choose the chart basis to lift the simultaneous basis of the reductions, extending along
the lifted flag. In fixed lifted coordinates let $I=(x_1,\ldots,x_r)$ and take the first $f_F$
numerators to span a fixed lift of $F$ containing $U_F$. A selected target coordinate pulls back
locally into
\[
                         I^p+p(x_{r+1}^p,\ldots,x_{f_F}^p).
\]
In fact its expansion in the chart basis has zero coefficients outside the lifted flat and
coefficients divisible by $p$ on the unselected indices in the flat. For a selected index replace
the basis numerator by a lift in $U_F$ before taking its $p$th power. For an unselected index the
leading $p$ kills all mixed terms in the power. This proves the containment, including denominators
which are units at the centre.

Subtract the terms in the second ideal before applying the previous weight calculation. The
subtracted terms contribute, after divided difference or divided differential, multiples of $x_i^p$
with $r<i\le f_F$, since $\dd(px_i^p a)=px_i^p\dd a$ over $R$. Each such term adds a full unit of
coefficient valuation. With $u$ such terms among the $l$ selected inputs we still get $pv_F(a)+h\ge
pu+p(l-u)=pl$.

A general section at $\dd x'_J$ may have coefficient order $-l$. The output therefore has
coefficient order at least $-\floor{h/p}$, sufficient for \eqref{duallattice}. The estimates hold on
every overlap. Local freeness extends the rational formulas across the boundary. The cocycle
identity follows from the product rule, and the identity on cohomology follows from the generic
Cartier formula and local freeness. This proves \eqref{split}.

\begin{proof}[Conclusion of Theorem~\ref{partial} when $n=p+1$]
Now $d=p$. The sum of \eqref{split} factors through and splits the canonical truncation $\tau_{\le
d-1}\cB^\bullet$, since it is an isomorphism on the cohomology sheaves there. Dualizing against
$M_0[-d]$ splits $\tau_{\ge1}\cC^\bullet$. Indeed the dual of $\cH^d(\cB^\bullet)[-d]$ gives exactly
$\cH^0(\cC^\bullet)$ by the local splittings.

After twisting by $nH'$, the top cohomology sheaf is $M_0(nH')=\OO_{X'}$. Its generator lifts to
degree-$d$ hypercohomology of the upper truncation. The obstruction to lifting further lies in
$H^{d+1}(X',\cH^0(\cC^\bullet)(nH'))=0$. Pullback of forms gives a morphism
\[
                       \cC^\bullet(nH')\longrightarrow f_{X*}K(pm).
\]
Indeed \eqref{primal} implies regularity of all coefficients since $h\le pr$, and along $D_F$ the
order in a logarithmic frame is at least $p(r-\floor{h/p})+h\ge pr\ge pm_F$. At the generic point
this morphism is an isomorphism. Lemma~\ref{class} now gives the deletion.
\end{proof}

\subsection{A linear test for the lifted flags}
For $N_0\subseteq\wt V$ define $T(N_0)=\{\ol v\in V:pv\in N_0\}$. This is independent of the lift $v$.
For a chain $\sigma$ the lifted flag in Theorem~\ref{partial}(b) exists precisely when
\begin{equation}\label{T}
                   T\left(\sum_{G\in\sigma,\ G\subseteq F}U_G\right)
                          \subseteq F\qquad(F\in\sigma).
\end{equation}
Necessity follows from $T(P)=\ol P$ for a direct summand $P$. Conversely work down the chain. Inside
the preceding lifted summand put the indicated sum in Smith normal form. Its generators are basis
vectors and $p$ times other basis vectors. Their combined reductions before multiplication by $p$
span $T$ of the sum, since the ambient module is a direct summand. Extend them to a basis of $F$
downstairs and lift the added vectors in the ambient module. The resulting summand contains the sum
and lifts $F$.

For fixed reductions these conditions are affine linear. Start with lifts of the selected generators
and correct each by $p$ times an unknown. For every initial segment of each chain lift a basis of
the relations on the reduced generators. The corresponding combinations, divided by $p$, must vanish
modulo the last flat. Different lifts of a relation change its quotient by an element of that flat.
These relations together with the generators account for the whole space $T$. At the endpoint the
extra reduction condition holds, for instance, for $\ol U_F=F\cap W_{n-f_F+r_F}$ from a general
complete flag $(W_i)$, by simultaneous adaptation to two flags.

\subsection{Lifting the resolved pair}\label{pair}
For completeness we identify the cohomological obstruction even when no selected subspaces are
given. One may use the maximal model or the model indexed by $\CC$. For the latter the connected
components of each restriction give the building set decomposition. The divisor formulas and the
local homotopy of Section~\ref{classes} still apply. Refining to the maximal model by blowups of
boundary strata pulls back the logarithmic bundles isomorphically and preserves their cohomology by
the projection formula, since these blowups have no higher direct images of the structure sheaf
\cite[Corollary 4.11]{Liu}.

Write $L=\OO_{X'}(nH'-\sum_Fm_FD'_F)$. By \eqref{quasi}, the projection formula for $f_X$ and
logarithmic Cartier \cite[Section 9]{EV}, we have
\[
 E_2^{i,j}=H^i(X',\Omega_{X'}^j(\log D')\otimes L)
                    \ \Longrightarrow\ \HH^{i+j}(X,K(b)).
\]
The space $E_2^{0,d}$ is one-dimensional. Formula \eqref{pull} with twist $nH'$ gives constants
downstairs, and $m_F\le f_F$ admits $1$. This generator survives exactly when $M$ admits a
successful deletion. Indeed the edge image is $E_\infty^{0,d}$, with no incoming differential. Its
restriction to the generic point detects nonvanishing because the target is a line bundle.
Lemma~\ref{class} identifies a nonzero image with nonzero top coefficient. Conversely a successful
deletion supplies a completed product satisfying the full orders on every flat.

In particular it suffices that
\[
          H^j(X',\Omega_{X'}^{d-j+1}(\log D')\otimes L)=0
                   \qquad(2\le j\le d).
\]
These are the possible targets before taking subquotients. If $(X,D)$ lifts smoothly to $R$ with
relative simple normal crossings boundary, the logarithmic Deligne--Illusie decomposition
\cite[10.17, Proposition 10.19]{EV} gives the result for $d\le p$. For $d>p$ the dual
truncation splits the top $p$ cohomology sheaves of $f_{X*}\Omega_X^\bullet(\log D)\otimes L$.
Indeed the ordinary Cartier trace pairs the logarithmic complex after Frobenius pushforward
with the corresponding complex twisted by $-D$ before pushforward, into
$\Omega_{X'}^d[-d]$. In a boundary coordinate the exponents $0,\ldots,p-1$ on one side
pair with $p,\ldots,1$ on the other in logarithmic frames. The inclusion from twist $-pD$
to twist $-D$ is a quasi-isomorphism by the local homotopy of Section~\ref{classes}.
By the projection formula the second complex is thus the first tensored with
$\OO_{X'}(-D')$ in the derived category. Dualizing the low-degree splitting and
twisting gives the asserted upper truncation. To lift the generator further one needs only the displayed vanishings with $p+1\le j\le d$, by the
truncation triangle in total degree $d+1$.

A lift of the linear arrangement preserving all ranks suffices for such a lift of the pair. The
intersections remain relative linear spaces, and bases adapted to their nested summands give the
relative blowup charts. One may first delete directions if the remaining list spans and still has at
least $c_F$ occurrences in every original $F\in\cA$. Apply the pair criterion to the smaller
arrangement and then Corollary~\ref{change}.

\section{A planar test in dimension four}\label{rankfour}
Assume $n=4$, $p\ge5$, \eqref{density} and $b_D\le p$ for every rank-two flat $D$. Work over an
algebraic closure. Among rank-three flats put
\[
           \cA_3=\{H:b_H>2p\},\qquad \cB_3=\{H:p<b_H\le2p\}.
\]
\begin{prop}\label{space}
The labels and the members of $\cA_3$ lift to $R$ preserving their incidences.
\end{prop}
\begin{proof}
In $\PP(V^*)$ the labels are planes and the members of $\cA_3$ are points of incident weight greater
than $2p$. No three of these points are collinear. Indeed planes through a line have total weight at
most $p$, so the incident weight at three collinear points is at most $4p+2p$.

If a lift fails, retain the support of a row relation detecting the incidence error as in
Section~\ref{plane}. At each retained plane the gradients from any three incident points are
independent by noncollinearity. Hence every retained plane contains at least four retained points.
Each retained point is on at least three retained planes, and if exactly three, their equations are
dependent, so they share a line.

Let $h$ be the number of retained points and $d$ the maximum number on an original plane. Count
incident weight first on all $h$ points and then on the $d$ points of a plane of weight $b$. Every
other plane meets the latter set in at most two. Thus
\[
                 h<2d,\qquad d(2p-b)<2(4p-b).
\]
As $b\le p$, $d$ is four or five.

For $d=5$, a plane with five points has weight $b>2p/3$. Two such planes violate the rank-two bound,
so there is just one, say $A$. Counting again gives $2ph<16p+p$ and $h\le8$. At each point $x$ of
$A$ two other retained planes are needed. Each uses at least two outside points, and distinct planes
through $x$ cannot use the same outside pair. There are therefore exactly three outside points. If
only two other planes occurred at $x$, the three including $A$ would have to share a line,
impossible since the other two share an outside point. Thus all three outside pairs occur in
distinct planes through each $x$. Each plane uses exactly one pair and exactly two points of $A$.
Fixing the outside pair partitions five points into pairs, a contradiction.

For $d=4$, $h\le7$. Three retained planes cannot share a line, since with $t\le2$ retained points on
the line their union contains at least $t+3(4-t)\ge8$ points. Thus each point belongs to at least
four retained planes and each pair to at most two. Counting at one point gives $2(h-1)\ge12$.
Equality throughout gives seven points and seven quadruples, with each point in four and each pair
in two. Their complementary triples contain every pair exactly once. Every five points contain a
quadruple, by taking the triple through the omitted pair. They span the four-space, since the plane
of that quadruple contains no fifth point.

Take the $4$-by-$7$ point matrix and a $3$-by-$7$ matrix whose rows span its kernel. Projection of
the kernel onto a coordinate set $S$ has dimension $|S|-4+\operatorname{rank}(A_{S^c})$ for the
point matrix $A$. Thus any two columns of the second matrix are independent and each complementary
triple is dependent. A proper subset closed under completing pairs to triples has size at most
three. Indeed triples through an outside point match each member with a distinct other outside
point. Hence the second matrix realizes precisely the seven Fano triples, impossible in odd
characteristic by Section~\ref{plane}.
\end{proof}

\begin{thm}\label{peel}
Form the bipartite graph of containments $D\subset H$ with $D$ of rank two and $H\in\cA_3\cup\cB_3$.
Keep $\cA_3$ fixed. Repeatedly delete any other vertex of current degree at most two. A successful
deletion exists if only fixed vertices remain, or if $\cA_3$ is empty and at most eight members of
$\cB_3$ remain.
\end{thm}
\begin{proof}
Choose a general hyperplane $W\subset V$ avoiding all labels, and lift it freely. In $\PP(W)$ the
points $\PP(W\cap D)$ and lines $\PP(W\cap H)$ have exactly the indicated incidences, by generality.
Fix the lines belonging to $\cA_3$ by intersecting the lifts of Proposition~\ref{space} with $\wt
W$. Restore deleted vertices in reverse order. Each has at most two imposed incidences, so it lifts
by taking the join of two points, the intersection of two lines, or any lift satisfying fewer
constraints.

In the second case the residual diagram lifts as well. Otherwise dualize the support of a detecting
row relation to obtain at most eight points with all degrees at least three on both sides. A line
with $D\ge4$ points contradicts $2D\le\binom{8-D}{2}$ by \eqref{pairs}. Seven points are impossible
and eight lift by the argument of Section~\ref{plane}, since $p\ne3$.

Use the lifted labels, the lifted point modules for $U_D$, the lifted line modules for $U_H$ in
$\cB_3$ and the full lifted $H$ in $\cA_3$. For lighter $H$ choose a lifted vector reducing into $H$
outside all its rank-two flats. On a chain $z\subset D\subset H$, the label and the selected point
reduce to a basis of $D$. In $\cA_3$ both belong to the lifted $H$. In $\cB_3$ the point belongs to
the selected line and the label is transverse to $\wt W$. In a lighter $H$ the three chosen vectors
are independent modulo $p$. This gives Theorem~\ref{partial}(a).
\end{proof}

For instance, the test works if $\cB_3$ is empty, or if $|\cB_3|\le3$ and all $b_D\le p/2$. For $t$
distinct $H_i$ through $D$ one has $\sum_i b_{H_i}\le4p+(t-1)b_D$. Thus no $D$ belongs to three
fixed vertices, and under the latter bound none belongs to two fixed vertices and one other vertex.
Every remaining $D$ after the first deletions then lies in at least two members of $\cB_3$. Each
such member meets at most two others, each in a single plane. This permits all remaining deletions.

\section{Saturated lines and deficit two}\label{saturated}
Continue with the least counterexample of Section~\ref{deficit}. A line in the vector space is
\emph{saturated} if it has multiplicity $p-1$. We first isolate the two directions supplied by a
smaller-dimensional deletion.

\subsection{The two vectors}
Suppose $V=F\oplus W$ with $\dim F=d\ge2$, $\dim W=h\ge1$ and $\delta(F)=2$. Write $A=M\cap F$, and
the $ph+2$ outside labels as $w_i+y_i$ for $i\in C$, with $w_i\in W$, $y_i\in F$. By
Theorem~\ref{least} their projections satisfy the density bound on all proper subspaces of $W$. For
$|L|=h+2$ and $|K|=h+1$ with the latter projecting onto $W$ put
\[
       t_L=\tau_W\left(\prod_{i\notin L}w_i\right),\quad
       u_K=\sum_{i\in K} c_i y_i,\quad
       v_K=\sum_{i\notin K}t_{K\cup\{i\}}y_i ,
\]
where the $c_i$ give the unique projected relation up to scale on $K$. The vectors are invariant
under shears $y_i\mapsto y_i-D(w_i)$. For $v_K$ use
\begin{equation}\label{derivative}
                       \sum_{i\notin K}t_{K\cup\{i\}}w_i=0.
\end{equation}
Indeed $\prod_{i\notin K}w_i$ is above top degree in $B(W)$. Differentiate it in all constant
directions and extract the top coefficient. The derivatives preserve the ideal of $p$th powers.

\begin{lem}\label{functional}
Suppose $\ell\in F^*$ is such that no $ph+1$ vectors $w_i+\ell(y_i)x$ in $W\oplus kx$ lie in the
graph of a linear functional on $W$. Then $\ell(u_K)\ell(v_K)\ne0$ for some $K$.
\end{lem}
\begin{proof}
Adjoin $p-2$ copies of $x$ to these vectors. The graph condition and projected counts give the
density bounds as in the deficit-one proof. Use minimality in rank $h+1<n$. A successful deletion
avoiding $x$ gives $K$, with $\ell(u_K)\ne0$ by independence and $\ell(v_K)\ne0$ by extracting one
further power of $x$.

Otherwise let $J$ be the $h$ remaining deleted indices and shear so that $y_j=0$ on $J$. Write
$a_i=\ell(y_i)$. The nonzero coefficient is $\sum_{\{i,j\}\subseteq C\del J} a_i a_j
t_{J\cup\{i,j\}}$. Twice it equals $\sum_{i\notin J}a_i\ell(v_{J\cup\{i\}})$. Since $p$ is odd one
summand is nonzero, and $a_i$ evaluates the corresponding $u$ for the normalization $c_i=1$.
\end{proof}

\begin{prop}\label{twosaturated}
Every nonzero proper flat of dimension at least two and deficit two contains at least two saturated
lines.
\end{prop}
\begin{proof}
Suppose there is at most one, and let $R_0$ be that line or zero if none exists. We seek an $\ell$
in the annihilator of $R_0$ as in Lemma~\ref{functional}. In $k^C$ quotient by the evaluation space
$\{(a(w_i))_{i\in C}:a\in W^*\}$. The image of $\ell\mapsto(\ell(y_i))_{i\in C}$ on $(F/R_0)^*$ is
contained in no single coordinate line of this quotient. Otherwise, except at one index, the offsets
modulo $R_0$ would agree with a linear map $W\to F/R_0$, by applying a basis of the dual. The
inverse image of its graph is a proper subspace of rank $h+\dim R_0$ containing at least
$ph+1+(p-1)\dim R_0$ labels, contrary to strictness.

Any three coordinate classes in the quotient are independent, since deleting three projections
leaves $ph-1>p(h-1)$ and hence still spans $W$. The image cannot be covered by the coordinate lines
either. A sum of nonzero elements on two different lines belongs to none. This argument works over
the original finite field as well. Choose $\ell$ outside that union and take $u=u_K,v=v_K$ from
Lemma~\ref{functional}. They both avoid $R_0$, so $A$ augmented by $u,v$ is a union of $p$ bases by
the line bounds and Theorem~\ref{least}.

For each basis $B$ of $A$ use $Q_B,\eta_s$ from Section~\ref{deficit}. Shear to make offsets zero on
a projected basis in $K$. The remaining offset in $K$ is proportional to $u$. If $\eta_s(u)\ne0$,
the set $(B\del\{s\})\cup K$ is a basis. Extract one offset from the remaining outside factors.
Failure gives
\begin{equation}\label{single}
                         \eta_s(u)Q_B(s,v)=0 .
\end{equation}
For distinct $s,t\in B$ we also have
\begin{equation}\label{double}
             Q_B(s,t)\big(\eta_s(u)\eta_t(v)-\eta_t(u)\eta_s(v)\big)=0.
\end{equation}
Otherwise some $i\notin K$ with $t_{K\cup\{i\}}\ne0$ has $u,y_i$ independent in these two
coordinates, by linearity in $v$. Deleting $(B\del\{s,t\})\cup K\cup\{i\}$ works, a contradiction.
Summing \eqref{double} over $t$, including the tautological term $t=s$, gives
$\eta_s(v)Q_B(s,u)=\eta_s(u)Q_B(s,v)=0$. Expanding $u$ gives $Q_B(u,v)=0$.

A successful deletion in the augmented list exists by minimality. The last equality rules out
avoiding both added vectors. Equation~\eqref{single} and its reverse rule out using one, by
completing the other deleted vectors to a basis of $A$ as before. If both are used, complete the
$d-2$ others by $s,t$ in $A$. Independence and the nonzero complementary coefficient contradict
\eqref{double}.
\end{proof}

\subsection{Two saturated directions}
\begin{prop}\label{uniform}
Let $x,y$ represent distinct saturated directions and $F=\langle x,y\rangle$. In $V/F$ some $h=n-2$
distinct projected directions are dependent. Consequently in a least counterexample of dimension
four there is at most one saturated line and every plane has deficit at least three.
\end{prop}
\begin{proof}
By Theorem~\ref{least} the only labels in $F$ are the $p-1$ copies of each of $x,y$. Suppose every
$h$ distinct projected directions are independent. Call these directions slopes, rescaling so the
$w_i$ agree at equal slopes. Use the preceding notation for $d=2$. A set $L$ with $t_L\ne0$ cannot
be independent upstairs, since its deletion would work. For each $K$ as before we also have
\begin{equation}\label{axes}
           (u_K)_x\ne0\ \Longrightarrow\ (v_K)_y=0,\qquad
           (u_K)_y\ne0\ \Longrightarrow\ (v_K)_x=0 .
\end{equation}
For the first implication remove $K$ and one copy of $y$. The complementary coefficient is
$(v_K)_y$. The second interchanges the axes.

\casehead{Producing relations}
For either coordinate functional $\ell$ on $F$, the hypothesis of Lemma~\ref{functional} holds.
Otherwise the inverse image of the graph would contain $ph+1$ outside labels and $p-1$ on the kernel
axis, violating strictness. Thus \eqref{axes} and the lemma give nonzero $u_K$ on each axis. In
particular $C$ spans $V$.

Fix $i\in C$ and let $\mathcal K_i$ be the sets $K\subseteq C\del\{i\}$ of size $h+1$ projecting
onto $W$ with $t_{K\cup\{i\}}\ne0$. We claim
\begin{equation}\label{allrelations}
                         \Span\{u_K:K\in\mathcal K_i\}=F .
\end{equation}
Take first $\ell=x^*$ and use $(w_j+\ell(y_j)z)_{j\ne i}$ and $p-1$ copies of $z$ in $W\oplus kz$.
These form $p$ bases by the preceding graph bound and the projected counts. A successful deletion
avoiding $z$ gives $K\in\mathcal K_i$ with $\ell(u_K)\ne0$. If $z$ is used, shear to make the
offsets zero at the remaining deleted indices $J$. A nonzero term of $\sum_{j\notin
J\cup\{i\}}\ell(y_j)t_{J\cup\{i,j\}}$ yields the same conclusion. Thus $K$ is independent upstairs
whereas $K\cup\{i\}$ is dependent. Deleting $i$ from $C$ preserves its span. The list
$(w_j+\ell(y_j)z)_{j\ne i}$ therefore spans $W\oplus kz$ for every nonzero $\ell\in F^*$, and the
argument applies to all such $\ell$. This proves \eqref{allrelations}.

\casehead{An exchange at one slope}
For $K\in\mathcal K_i$ with $u_K\ne0$, put $L=K\cup\{i\}$. The unique relation on its full labels
has support $S$ containing $i$. Choose $c$ outside the span of $L$ from $C$. The functional
\[
                     w\longmapsto\tau_W\left(w\prod_{j\notin L\cup\{c\}}w_j\right)
\]
is nonzero on $w_c$ but zero on $w_s$ for $s\in S$, since replacing $s$ by $c$ would give a basis.
Thus $S$ projects into a proper space. Its distinct slopes are independent by hypothesis, so each
occurs at least twice in $S$. In particular the slope of $i$ occurs in $K$.

Suppose this slope carries different full labels. Let $D$ span their differences. If $K$ has $h+1$
distinct slopes, the support $S$ must consist of the pair at the slope of $i$. Applying the same
reasoning to every other occurrence outside $K$ of that slope, whose replacement leaves the
coefficient unchanged, forces all its labels equal. Thus $K$ has $h$ slopes with one repeated. The
vector $u_K$ is proportional to the nonzero difference at the repeated slope. If this is the slope
of $i$, then $u_K\in D$. Otherwise replace the pair at the slope of $i$ in $L$ by any pair there.
Independent differences would give a basis with the same nonzero coefficient. Hence $0\ne
D\subseteq\langle u_K\rangle$, again giving $u_K\in D$.

Equation~\eqref{allrelations} yields $D=F$. Hence the repeated slope must be that of $i$, and $L$
contains three labels there. Replace those three by labels with independent differences, possible
since $D=F$. This gives the forbidden basis. Thus every slope carries a single full label up to
repetition.

\casehead{Finishing the exchange}
Call an independent $(h+1)$-set $K$ projecting onto $W$ active if some $i$ has $K\in\mathcal K_i$.
Such sets exist by \eqref{allrelations}. Their slopes are distinct, and only copies of members of
$K$ can contribute to $v_K$. For $s\in K$ let $a_s$ sum $t_{K\cup\{i\}}$ over the copies $i\notin K$
of $s$. At least one $a_s$ is nonzero since the equal summands of a contributing group number at
most $p-2$. By \eqref{derivative}, $\sum_{s\in K}a_sw_s=0$. This relation has full support, so
$v_K=\sum_{s\in K}a_sy_s$ is a nonzero multiple of $u_K$. Thus $u_K$ lies on an axis by
\eqref{axes}.

Fix such $K,i$ and take $c\in C$ outside the span of $K$. Write $B=K\cup\{c\}$. The $h+2$ vectors
$u_{B\del\{a\}}$, $a\in B$, are pairwise nonproportional, since the relations have distinct supports
and lift injectively by independence of $B$. Thus at most two of the sets are active, one being $K$.
Choose $b\in K$ so that $B\del\{a\}$ is inactive for all $a\in K\del\{b\}$. Express $w_c=\sum_{a\in
K\del\{b\}}d_aw_a$ in those $h$ slopes. Multiplying by the product outside $B\cup\{i\}$ and applying
$\tau_W$ gives
\[
           0\ne t_{K\cup\{i\}}
                =\sum_{a\in K\del\{b\}} d_a t_{(B\del\{a\})\cup\{i\}}=0 .
\]
Here $i\notin B$ because it is a copy of a member of $K$. The contradiction proves the first claim.
At $h=2$ any two distinct directions are independent, so the final assertion follows from
Proposition~\ref{twosaturated}.
\end{proof}

\section{Why partial lifting cannot suffice in general}\label{limits}
\begin{thm}\label{failure}
For each prime $p\ge11$ some union of $p$ bases over $\F_p$ has a successful deletion but satisfies
neither lifting condition in Theorem~\ref{partial}, even over an algebraic closure. One can take
\[
             n\le \min\{p-1,\,5\floor{\log_2 p}+3\}.
\]
For sufficiently large $p$ one can require that only connected flats witness the incompatibility and take
\[
                         n\le(1+o(1))\frac{\log p}{\log\log p}.
\]
\end{thm}

Both lifting conditions imply that for any two comparable proper flats $A<B$, the modules $U_A,U_B$
lie in one lift of $B$. In (a) extend their coordinate sum, and in (b) use the lifted flag.

\begin{lem}\label{force}
Suppose a proper flat $F$ of rank $k_0\ge3$ is spanned by directions $S$, with $b_F>(k_0-2)p$ and
$b_{\langle x,y\rangle}>p$ for all distinct $x,y\in S$. The necessary condition forces all selected
lifts of the directions in $S$ into a single lift of $F$.
\end{lem}
\begin{proof}
Each selected pair plane has rank two and therefore contains both lifted directions. If $U_F$ is
full there is nothing to show. Otherwise it has rank $k_0-1$. Choose $x\in S$ outside $\ol U_F$.
There is a unique lift of $F$ containing $U_F$ and the lift of $x$, namely their sum. Applying the
condition to $\langle x,y\rangle<F$ puts every other lifted direction in that same sum.
\end{proof}

\subsection{Encoding a failed incidence}
Start with $m\le p$ projective points $z_i$ in a three-space $W$ including a projective frame, and
specified collinear triples which cannot lift over $R$. Put $s=(p+1)/2$. Give the four frame points
$s$ copies each and all other points one copy. A two-space contains at most two frame points and
hence at most $2s+m-4\le2p$ occurrences. The total $4s+m-4$ is at most $3p$. By Edmonds' theorem
complete the list to $p$ bases in $W$.

For each point outside the frame add a new independent coordinate $e_i$ and replace its designated
occurrence in its basis by the pair
\[
                        u_i=e_i,\qquad v_i=z_i-e_i .
\]
In every other basis include just one of the two, using $s$ copies of each overall. Each enlarged
list is a basis since $u_i+v_i=z_i$. The new dimension is $m-1$. Proposition~\ref{eliminate}
successively reduces the partition problem to rank three, so the deletion exists.

A prescribed triple with $l$ doubled points gives a circuit of $3+l$ directions of rank $2+l$.
Indeed any relation must have equal coefficients on the two members of each pair, leaving exactly
the original triple relation. Its span has weight at least $(3+l)s>lp$, and each pair plane has
weight at least $2s>p$. Lemma~\ref{force}, or the full pair plane if $l=0$, puts the lifted circuit
in a summand of the same rank. Any basis of the circuit lifts to a basis of that summand. Hence its
relation lifts with unit coefficients. Quotient by the lifted $u_i$, whose reductions are
independent. The images of the lifted $v_i$ and the frame points now lift the original points with
every prescribed incidence, a contradiction.

\subsection{Short nonliftable configurations}
For $p\ge29$ read the binary digits of $p$ from the leading one, using a doubling and, when needed,
an addition of one. There are $T_0\le2a$ steps $t\mapsto t+b$, where $a=\floor{\log_2 p}$, and at
most $a$ distinct increments since the first doubling already uses $1$. Use
\[
 H=(1:0:0),\quad J=(0:1:0),\quad
 X_t=(t:0:1),\quad Y_t=(t:1:1),\quad D_b=(b:1:0).
\]
Take $H,J,X_0,Y_0$, all $X_t,Y_t$ for pre-step values, and the $D_b$. Prescribe the horizontal rows
through $H$, the vertical pairs through $J$ including $X_0,Y_0$, and the triples
\[
          H,J,D_b\qquad X_0,Y_b,D_b\qquad X_t,D_b,Y_{t+b}.
\]
The final output is $Y_0$. Each row membership uses the join of $H$ with $X_0$ or $Y_0$. The points
$H,J,X_0,Y_1$ form a frame. In a lift fix $H,J,X_0$ as coordinate points and normalize $X_1,Y_0$ by
diagonal scaling. The lifted abscissae of $X_t,Y_t$ agree, say $s_t$, with $s_1=1$. The triples
force $D_b=(s_b:1:0)$ and $s_{t+b}=s_t+s_b$. The final step would give $p=0$ in $R$.

There are at most $4+5a$ points and $4T_0+2a+1\le10a+1$ triples. The point count is at most $p$ for
$p\ge29$. At $p=23$ use $1,2,3,6,12,24$ with last output $Y_1$. The $18$ points force $24=1$ in $R$.

For the remaining primes start at the coordinate points $0,1,2$ and $3=(1:1:1)$. Each entry $ab/cd$
appends the intersection of the joins $ab$ and $cd$. The symbol $\mathrm A$ means $10$. In the last
column the final point must lie on the indicated join.
\begin{center}
\small
\begin{tabular}{@{}r*{8}{c}c@{}}
\toprule
$p$&4&5&6&7&8&9&$\mathrm A$&11&Join\\
\midrule
11&23/01&13/02&45/03&26/01&02/16&26/38&19/48&--&37\\
13&02/13&01/23&45/12&06/13&27/03&48/36&02/58&--&19\\
17&13/02&01/23&03/45&02/16&12/45&08/37&01/69&59/3A&26\\
19&03/12&13/02&01/45&01/23&36/02&26/57&39/48&47/26&1A\\
\bottomrule
\end{tabular}
\end{center}
Primitive integer cross products give the final point and the coefficients of the final line. Up to
signs, the four pairs in table order are
\[
\begin{array}{cc}
 (4,-2,3),\,(-1,2,-1) & (-2,0,1),\,(-5,0,3)\\
 (-7,5,-3),\,(1,-2,0) & (-1,1,2),\,(-7,0,6).
\end{array}
\]
The absolute dot product in each pair is $p$. The same cross products, reduced modulo $p$
at each step, give nonzero intersections distinct from the preceding points. Fixing the
frame makes every intersection compulsory upstairs, so the last
incidence fails. The resulting dimensions are $10,10,11,11$.

For direct verification, the common frame is $0=(1:0:0)$, $1=(0:1:0)$,
$2=(0:0:1)$ and $3=(1:1:1)$. The table gives primitive integral coordinates for all
remaining points. Each column is reduced modulo the indicated prime.
\begin{center}
\small
\begin{tabular}{@{}rcccc@{}}
\toprule
Point & $p=11$ & $p=13$ & $p=17$ & $p=19$\\
\midrule
4 & $(1,1,0)$ & $(1,0,1)$ & $(-1,0,-1)$ & $(0,1,1)$\\
5 & $(-1,0,-1)$ & $(-1,-1,0)$ & $(-1,-1,0)$ & $(-1,0,-1)$\\
6 & $(2,1,1)$ & $(0,-1,1)$ & $(-2,-1,-1)$ & $(1,-1,0)$\\
7 & $(2,1,0)$ & $(1,-1,1)$ & $(-2,0,-1)$ & $(-1,-1,0)$\\
8 & $(2,0,1)$ & $(1,-1,-1)$ & $(0,-1,1)$ & $(-2,0,-1)$\\
9 & $(-4,-2,-3)$ & $(-3,-1,-5)$ & $(-3,1,-1)$ & $(1,-1,2)$\\
10 & $(4,-2,3)$ & $(-2,0,1)$ & $(-1,2,0)$ & $(-6,-4,-7)$\\
11 & -- & -- & $(-7,5,-3)$ & $(-1,1,2)$\\
\bottomrule
\end{tabular}
\end{center}
\subsection{Connected witnesses}
We give the construction also for the binary configurations when $p\ge4096$. Double \emph{all} $m$
points, so that the dimension is $m+3$. For each unordered pair $x,y$ among the six directions of
any prescribed triple add a single direction $x+c_{xy}y$, orienting the pair arbitrarily and using a
separate nonzero parameter for each distinct pair. Charge it to the index of $x$. If $D$ additions
are made, we require
\[
                            D+1<s,\qquad m+D<p .
\]
For the binary configuration $D\le15(10a+1)$, which suffices from $a=12$ onward by comparison with
$2^a$. Each pair plane is connected, and the six original directions form a circuit spanning their
rank-five flat. Adding directions in its span preserves connectedness. Lemma~\ref{force} therefore
gives the obstruction using connected flats alone.

Here is a completion that still admits a successful deletion. In a basis $f_1,f_2,f_3$ of $W$ let
$j(i)$ be the first nonzero coordinate of $z_i$, and let $d_i$ count the charges at $i$. Include
$p-M_j$ copies of $f_j$, where $M_j=\sum_{j(i)=j}(1+d_i)$. Assign a separate colour among $p$
colours to each index and each addition. At index $i$ put both $u_i,v_i$ in its colour and one in
each other colour, using $s$ copies of each. For an addition $x+c_{xy}y$ require the mate of $x$ and
also $y$ in its colour. When the indices coincide the requirements agree. There are at most $D<s-1$
prescribed single choices per index, so they can all be met. In each assigned colour omit $f_{j(i)}$
for its index or charge, giving all three $f_j$ to unused colours. Each colour is a basis, since the
pair or the addition recovers $z_i$.

Delete one copy of every $u_i$ and each $f_j$. Its complementary coefficient is multiaffine in the
parameters. At zero let $d'_i$ of the $d_i$ charged factors specialize to $v_i$. Extracting
$e_i^{p-1}$ at that index gives
\[
                   \pm\binom{s+d'_i}{1+d_i}z_i^{1+d_i},
\]
with nonzero scalar since $1+d_i\le s+d'_i<p$. The lexicographic leading term of $\prod_i
z_i^{1+d_i}$ in $f_1>f_2>f_3$ has exponents $M_j$. It supplies the required coefficient.
Interpolation on $(\F_p^*)^D$ gives a nonzero choice of all parameters. Moreover every hyperplane
misses at least six distinct directions. It misses some $x$ in a six-element circuit and, for each
of the other five $y$, misses $y$ or the added direction on their plane. The witnesses are distinct
because every three circuit elements are independent.

\subsection{Reducing the dimension}
Choose $B\ge2$ with $2B+1<p$. First construct $X_t,Y_t$ for $0\le t<2B$ using $H,J,D_1$ and
successive additions of one. For each digit $0\le b<B$ add
\[
                    C_b=(-b:-1:B-1),\qquad C'_b=(-b:B:B-1).
\]
Force $C_b$ by the joins $X_0Y_b,X_1Y_{B+b}$ and $C'_b$ by $Y_0X_b,Y_1X_{B+b}$. Their defining lines
stay distinct after reduction. A determinant gives the projections
\[
                X_t\xrightarrow{C_b}Y_{Bt+b},\qquad
                Y_t\xrightarrow{C'_b}X_{Bt+b},
\]
also over $R$. Read the digits of $p$ in base $B$, starting on the first row at the leading digit,
alternating rows and prescribing each incidence and row membership. Identify coincident points. The
final point is the existing point of abscissa zero on its row, whereas a lift forces abscissa $p$.

There are at most $6B+3+\floor{\log_B p}$ points and $O(B+\log_B p)$ prescribed triples. With
$B=\floor{\log p/(\log\log p)^2}$ for large $p$, the number of additions in the connected
construction is $o(p)$ and its dimension is at most $6B+6+\floor{\log_B p}$. This proves
Theorem~\ref{failure}.

\subsection*{Acknowledgment}
OpenAI's ChatGPT assisted in developing and checking the arguments, including
the exchange proof in characteristic three and the reductions by subspace counts,
and in revising the exposition. The proofs do not require a computer search.


\begin{thebibliography}{99}

\bibitem{ALM} N. Alon, N. Linial and R. Meshulam,
\emph{Additive bases of vector spaces over prime
fields},
J. Combin. Theory Ser. A \textbf{57} (1991), 203--210.

\bibitem{Davis} C. Davis, \emph{A logarithmic period for the Saxton--Yu permanent conjecture},
online manuscript, 14 December 2026, \texttt{itsdavis.com/solved-conjectures/results/saxton-yu/proof/}.
Written argument by OpenAI Codex.

\bibitem{DP} C. De Concini and C. Procesi, \emph{Wonderful models of subspace arrangements},
Selecta Math. (N.S.) \textbf{1} (1995), 459--494.

\bibitem{DI} P. Deligne and L. Illusie,
\emph{Rel\`evements modulo $p^2$ et d\'ecomposition du
complexe de de Rham},
Invent. Math. \textbf{89} (1987), 247--270.

\bibitem{Matrix} M. DeVos, \emph{Matrix choosability},
J. Combin. Theory Ser. A \textbf{90} (2000), 197--209.

\bibitem{Dev} M. DeVos, \emph{The Alon--Tarsi basis conjecture}, Open Problem Garden, 2007.

\bibitem{Ed} J. Edmonds, \emph{Minimum partition of a matroid into independent subsets},
J. Res. Nat. Bur. Standards Sect. B \textbf{69B} (1965), 67--72.

\bibitem{EV} H. Esnault and E. Viehweg,
\emph{Lectures on Vanishing Theorems},
DMV Seminar \textbf{20}, Birkh\"auser, 1992.

\bibitem{Sums} A. Jafari, \emph{Additive bases in fixed dimension and the number of attainable sums}, companion manuscript, 2026.

\bibitem{Li} L. Li, \emph{Wonderful compactification of an arrangement of subvarieties},
Michigan Math. J. \textbf{58} (2009), 535--563.

\bibitem{Liu} R. Liu, \emph{Vanishing theorems on wonderful varieties},
arXiv:2511.00696 (2025).

\bibitem{Rado} R. Rado, \emph{A theorem on
independence relations},
Quart. J. Math. Oxford Ser. \textbf{13} (1942), 83--89.

\bibitem{Stacks} The Stacks Project Authors, \emph{The Stacks Project},
Tag 056V,
Tag 054K and
Tag 02H6.

\bibitem{WY} H. Wu and N. Yang, \emph{Proof of the weighted permanent conjecture},
arXiv:2612.29378v1 (2026).

\end{thebibliography}
\end{document}